\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,needspace}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Maximum size with prescribed diameter: Hamilton cycles and Hamilton-connectedness}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\diam}{\operatorname{diam}}
\title{Maximum size with prescribed diameter:\\Hamilton cycles and Hamilton-connectedness}
\author{}
\date{}
\makeatletter
\renewcommand{\@maketitle}{\begin{center}\LARGE\@title\par\end{center}\vspace{1ex}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We determine the maximum size of a $2$-connected nonhamiltonian graph
with prescribed order and diameter, and characterize all graphs attaining
the maximum. We also solve the corresponding problem for $3$-connected
graphs that are not Hamilton-connected when the diameter is two, three,
or at least five, and when the diameter is four and the order is at least
$21$. The diameter-two cases follow from known extremal theorems.
For larger diameters, we compare the graph with the complete graph on
each distance layer and each pair of consecutive layers. Longest cycles,
longest paths with prescribed ends, and closure determine the number of
missing edges and the equality cases. The proofs do not use computer
enumeration.
\end{abstract}

\section{Introduction}

All graphs are finite, simple and undirected. The order and size of a
graph $G$ are $|V(G)|$ and $e(G)=|E(G)|$, respectively. We write
$d_G(v)$ and $N_G(v)$ for the degree and neighborhood of a vertex $v$,
$\delta(G)$ for the minimum degree, and $\kappa(G)$ for the vertex
connectivity. A graph is $k$-connected if $\kappa(G)\ge k$. The distance
between two vertices is the length of a shortest path joining them;
$\diam(G)$ is the greatest such distance. The length of a path or cycle
is its number of edges. A graph is Hamiltonian if it has a spanning
cycle, and is Hamilton-connected if every two distinct vertices are the
ends of a spanning path. These are different conditions, and we study
their failures separately.

The number of edges needed to force these properties has been studied
with several additional restrictions. Ore~\cite{Ore1961} proved that
an $n$-vertex nonhamiltonian graph has at most $\binom{n-1}{2}+1$
edges. Erd\H{o}s~\cite{Erdos1962} included a lower bound on the minimum
degree: if $1\le k\le t=\lfloor(n-1)/2\rfloor$ and $\delta(G)\ge k$,
then every nonhamiltonian $G$ satisfies
\[
 e(G)\le\max\left\{\binom{n-k}{2}+k^2,
                         \binom{n-t}{2}+t^2\right\}.
\]
Both terms are attained by suitable graphs of the form
$K_j\vee(K_{n-2j}\cup jK_1)$, where $j\in\{k,t\}$.
Here $K_s$ is the complete graph of order $s$, $\cup$ denotes disjoint
union, and $\vee$ denotes the join of two disjoint graphs. These
examples have connectivity $j$ and diameter two. Thus the same maximum
holds when the minimum-degree condition is replaced by
$\kappa(G)\ge k$; this connectivity form was also obtained by
Ota~\cite{Ota}. Byer and Smeltzer~\cite{ByerSmeltzer} studied edge
bounds under connectivity restrictions. Zhan and Zhang~\cite{ZhanZhang}
subsequently determined the maximum for connectivity \emph{equal to}
$k$, together with the equality graphs. Their second term is
$\binom{n-t}{2}+t(t-1)+k$. The distinction between exact connectivity
and a lower bound is necessary when the extremal graph has connectivity
greater than $k$.

Kopylov~\cite{Kopylov} determined the maximum size of a $2$-connected
graph when its order and an upper bound on its longest cycle are
prescribed. F\"uredi, Kostochka and Luo~\cite{FKL2017,FKL2018}
proved stability results for Erd\H{o}s's bound and extended it to
counts of complete subgraphs and other fixed subgraphs. Zhang~\cite{ZhangCliques}
determined clique bounds with prescribed order, circumference and
minimum degree; the circumference is the length of a longest cycle.
These results describe how large size restricts a nonhamiltonian graph,
but they do not prescribe its diameter.

For Hamilton-connectedness, Ore~\cite{Ore1963} proved the edge bound
$\binom{n-1}{2}+2$ for a graph that is not Hamilton-connected.
Ho, Lin, Tan, Hsu and Hsu~\cite{Ho} included a lower bound on minimum
degree. For $3\le k\le t=\lfloor n/2\rfloor$, the sharp bound is
\[
 e(G)\le\max\left\{\binom{n-k+1}{2}+k(k-1),
                         \binom{n-t+1}{2}+t(t-1)\right\}.
\]
Its sharpness examples are
$K_j\vee(K_{n-2j+1}\cup(j-1)K_1)$ for the applicable endpoint
values $j=k,t$. They again have diameter two and connectivity $j$,
so the same maximum holds under $\kappa(G)\ge k$.
Zhang~\cite{ZhangHC} solved the problem with minimum degree
\emph{equal to} $k$ and characterized the extremal graphs. In that
problem the second term becomes
$\binom{n-t+1}{2}+t(t-2)+k$. The same paper also considers clique
counts. We use the lower-bound version of connectivity throughout.

There is also a classical extremal theorem in which diameter replaces
the restriction on spanning paths or cycles. Ore~\cite{Ore1968}
determined the maximum size of a connected graph of order $n$ and
diameter $d\ge2$: it is $\binom{n-d+2}{2}+d-3$.
He also solved the $k$-connected version. For $d=3$ the maximum is
$\binom{n-1}{2}$. These statements require the feasibility condition
$n\ge k(d-1)+2$. For $d\ge4$, write $q=n-k(d-1)-2$; the maximum is
\begin{equation}\label{eq:ore-baseline}
 h_k(n,d)=(d-1)\binom{k}{2}+(d-2)k^2+2k+
                         \frac{q(q+6k-1)}2.
\end{equation}
For $k\ge2$, its equality graphs have singleton end layers, complete
internal layers of order at least $k$, all edges between consecutive
layers, and no other edges. All vertices beyond the minimum layer
sizes occur in one internal layer or two consecutive internal layers,
neither adjacent to an end layer. Qiao and Zhan~\cite{QiaoZhan}
and Zhang~\cite{ZhangDiameter} supplied short proofs of the connected
and $k$-connected theorems, respectively. In a different direction,
Fedoryaeva~\cite{Fedoryaeva} proved that, among labelled graphs of a
fixed diameter, as the order tends to infinity, the proportion that are Hamiltonian tends to one for
diameters at most three and to zero for diameters at least four.
That result concerns typical graphs and imposes no connectivity
condition; it does not determine an extremal size.

We study the following two maxima, only when the defining classes are
nonempty:
\begin{align*}
 M(n,d)&=\max\{e(G):|V(G)|=n,\ \diam(G)=d,\ \kappa(G)\ge2,
                             \ G\text{ nonhamiltonian}\},\\
 N(n,d)&=\max\{e(G):|V(G)|=n,\ \diam(G)=d,\ \kappa(G)\ge3,
                             \ G\text{ not Hamilton-connected}\}.
\end{align*}
The diameter-two values are consequences of the results just recalled.
For diameter three, we prove $M(n,3)=\binom{n-2}{2}+2$ for $n\ge7$
and $N(n,3)=\binom{n-2}{2}+3$ for $n\ge8$.
For $d\ge4$ and $q=n-2d\ge1$, the value of $M(n,d)$ is
$h_2(n,d)-q-2$, except that one further edge is lost when
$d\in\{4,5\}$ and $q\ge2$. For the second problem,
$N(n,4)=\binom{n-3}{2}$ when $n\ge21$, and
$N(n,d)=h_3(n,d)-3$ for every $d\ge5$ and $n\ge3d-1$.
We characterize all extremal graphs in these ranges. Their descriptions
and the precise statements appear in Sections~2 and~3. In particular,
we make no assertion here about $N(n,4)$ for $11\le n\le20$.

Our proofs compare each graph with the graph obtained by completing
its distance layers and all consecutive joins. A common counting
identity separates the loss caused by the sizes of the layers from
the loss caused by missing edges. A longest cycle through a diametral
pair, or a longest path with prescribed ends through that pair, then
forces enough missing edges. Equality restricts these missing edges
to a few layers. Closure handles the remaining small-diameter cases.
Section~2 treats nonhamiltonian graphs, Section~3 treats graphs that
are not Hamilton-connected, and Section~4 discusses the restrictions
and further questions.

We record the notation and standard tools used in the proofs.
For nonempty graphs $F_0,\ldots,F_d$, let
$\mathcal C(F_0,\ldots,F_d)$ be their disjoint union with every two
consecutive parts completely joined and no edges between
nonconsecutive parts. We call these parts layers. When all parts are
complete, we abbreviate $\mathcal C(K_{s_0},\ldots,K_{s_d})$ to
$C(s_0,\ldots,s_d)$ and call it a complete chain. Write
$I_s=\overline K_s$; a superscript $I$, as in $3^I$, replaces a
complete part by the independent graph of that order. Reversing all
layers produces an isomorphic graph. The notation $G[S]$ denotes an
induced subgraph, $G-S$ deletes the vertices of $S$, and $c(G)$ is
the number of components of $G$. A nonedge is a pair of distinct
nonadjacent vertices. Within a fixed ambient graph, $N_F(v)$ denotes
the neighbors of $v$ in the vertex set of a subgraph $F$.
A complete bipartite graph with part sizes $a,b$ is denoted by $K_{a,b}$.
A linear forest is a disjoint union of paths, including possible
isolated vertices. An allowable edge for a layering joins two
vertices in the same layer or in consecutive layers.

We use Menger's theorem~\cite{Menger} and its fan form: in a
$k$-connected graph, if $v\notin S$ and $|S|\ge k$, then there are
$k$ paths from $v$ to distinct vertices of $S$, meeting each other
only at $v$ and meeting $S$ only at their other ends.
We also use the Bondy--Chv\'atal closure theorem~\cite{BC}.
Adding a nonedge $uv$ with $d(u)+d(v)\ge n$ preserves Hamiltonicity;
the threshold $n+1$ preserves Hamilton-connectedness.
Degrees are updated after each addition. We use closure only for
these spanning properties, without claiming that it preserves diameter.
Finally, a Hamiltonian graph satisfies $c(G-S)\le|S|$ for every
nonempty $S$. A Hamilton-connected graph satisfies
$c(G-S)\le|S|-1$ for $|S|\ge2$: choose both ends of a spanning path
in $S$ and delete $S$ from that path. These necessary conditions
will verify several constructions.

\begin{lemma}\label{lem:layers}
Let $k\in\{2,3\}$ and let $G$ be a $k$-connected graph of diameter
$d\ge4$. Choose a vertex $x$ of eccentricity $d$, meaning that its
greatest distance to another vertex is $d$, and let
$D_i=\{v:\operatorname{dist}_G(x,v)=i\}$. Write $|D_0|=1$,
$|D_i|=k+a_i$ for $1\le i<d$, and $|D_d|=1+a_d$.
Thus $q=\sum_{i=1}^d a_i=n-k(d-1)-2$.
Let $H=C(|D_0|,\ldots,|D_d|)$ on these vertex classes, and let
$r=e(H)-e(G)$. With $h_k$ as in~\eqref{eq:ore-baseline},
\[
 h_k(n,d)-e(G)=r+P_k,\qquad
 P_k=(k-1)(a_1+a_{d-1})+(2k-1)a_d+
        \sum_{\substack{1\le i<j\le d\\j-i\ge2}}a_i a_j.
\]
\end{lemma}
\begin{proof}
Each internal layer separates $x$ from any vertex of $D_d$, so has
at least $k$ vertices. An edge joins vertices whose distances from
$x$ differ by at most one. Hence all $a_i$ are nonnegative and
$G$ is a spanning subgraph of $H$.
The chain with layer sizes $1,k,\ldots,k,1$ has
$B=(d-1)\binom{k}{2}+(d-2)k^2+2k$ edges.
An added vertex in a layer $2,\ldots,d-2$ meets $3k$ vertices of
this chain; the corresponding counts in layers $1,d-1$ and $d$
are $2k+1$ and $k+1$, respectively. Among the added vertices,
two are adjacent exactly when their layers coincide or are consecutive.
Consequently
\[
 e(H)=B+3kq-(k-1)(a_1+a_{d-1})-(2k-1)a_d
          +\sum_{i=1}^d\binom{a_i}{2}
          +\sum_{i=1}^{d-1}a_i a_{i+1}.
\]
The last two sums equal
$\binom q2-\sum_{j-i\ge2}a_i a_j$, since they count all pairs of
added vertices except pairs in nonconsecutive layers. As
$B+3kq+\binom q2=h_k(n,d)$, subtraction of $r$ proves the identity.
\end{proof}

\section[Maximum size of a 2-connected nonhamiltonian graph]{Maximum size of a $2$-connected nonhamiltonian graph}

The class defining $M(n,d)$ is nonempty exactly when $d\ge2$ and
$n\ge2d+1$. Indeed, Menger's theorem provides two internally disjoint
paths between vertices at distance $d$. Each has at least $d$ edges,
and their union is a cycle of length at least $2d$. Thus $n\ge2d$,
and equality would make this cycle Hamiltonian. Diameter one forces
a complete graph. The constructions below prove sufficiency.

\subsection{Diameter two}
\begin{theorem}\label{thm:nh-d2}
For $n\ge5$ and $t=\lfloor(n-1)/2\rfloor$,
\[
 M(n,2)=\max\left\{\binom{n-2}{2}+4,\binom{n-t}{2}+t^2\right\}.
\]
All extremal graphs are $K_k\vee(K_{n-2k}\cup kK_1)$, where
$k\in\{2,t\}$ and its edge count attains the displayed maximum.
\end{theorem}
\begin{proof}
The upper bound is Erd\H{o}s's theorem~\cite{Erdos1962}, since
$2$-connectivity implies minimum degree at least two.
We verify the complete equality statement using Chv\'atal's
degree criterion~\cite{Chvatal}, without reproving that criterion.
If $d_1\le\cdots\le d_n$ are the degrees of a nonhamiltonian graph,
then some $2\le k\le t$ satisfies $d_k\le k$ and
$d_{n-k}\le n-k-1$. The three blocks of degrees, of sizes
$k,n-2k,k$, therefore have bounds $k,n-k-1,n-1$.
Their sum yields $e(G)\le\binom{n-k}{2}+k^2$.
This quadratic is strictly convex in $k$, so equality in the stated
maximum requires $k\in\{2,t\}$ and equality in every degree bound.
The last $k$ vertices are universal. Each of the first $k$ vertices
has precisely those universal vertices as neighbors, while every
middle vertex is adjacent to all other middle vertices. Thus the
graph has the stated form.
Conversely, this graph has diameter two and connectivity $k$.
Deleting its universal $k$-clique leaves $k+1$ components, so it
is nonhamiltonian. Its edge count is $\binom{n-k}{2}+k^2$,
which proves attainment and finishes the equality classification.
\end{proof}

\subsection{Diameter three}

For $n\ge7$, let $T_n$ have vertex classes $X,A,B,\{y\}$, where
$|X|=|A|=2$ and $|B|=n-5$. The set $X$ is independent, $A\cup B$
is a clique, each vertex of $X$ has neighborhood $A$, and $N(y)=B$.
Let $J_7=\mathcal C(K_1,K_2,I_3,K_1)$.

\begin{theorem}\label{thm:nh-d3-equality}
If $G$ is a nonhamiltonian $2$-connected graph of order $n\ge7$ and
diameter three, then
\[
e(G)\le\binom{n-2}{2}+2.
\]
Equality holds if and only if $G\cong T_n$, or $n=7$ and $G\cong J_7$.
\end{theorem}

\begin{proof}
The graph $T_n$ has $\binom{n-3}{2}+4+(n-5)=\binom{n-2}{2}+2$
edges, and $J_7$ has $2+1+6+3=12$ edges. In each graph, vertices
in the first and last classes are at distance three, and every pair
is at distance at most three. Each internal class has at least two
vertices, so deleting any one vertex leaves a connected graph.
Deleting $A$ from $T_n$ leaves three components, which excludes a
Hamilton cycle. In $J_7$, the first singleton and the independent
triple form an independent set of size four, so $J_7$ is also
nonhamiltonian.

Conversely, suppose that $e(G)\ge\binom{n-2}{2}+2$. Choose vertices
at distance three and take distance layers $\{x\},A,B,C$ from one
of them, with $|A|=a$, $|B|=b$ and $|C|=c$. The sets $A$ and $B$
separate the chosen vertices, so $a,b\ge2$, and $c\ge1$.
Let $H$ be the graph obtained by completing the layers and the joins
between consecutive layers, and let $r=e(H)-e(G)$. Counting its
edges yields $e(H)=\binom{n-1}{2}-a(c-1)$, and hence
\begin{equation}\label{eq:nh-d3-budget}
r+a(c-1)\le a+b+c-3.
\end{equation}
We will use the following elementary fact. In a clique of order at
least four, every linear forest with at most three edges is contained
in a Hamilton cycle. To see this, order the path components and the
remaining isolated vertices cyclically, and join consecutive ends.
If there is only one component, join its two ends. Thus a vertex
outside the clique can be inserted into such a cycle by replacing
a specified edge with a path through that vertex.

\emph{Case 1: $c=1$.}
Write $C=\{y\}$, $Q=A\cup B$ and $N=|Q|=n-2$. Every vertex of
$Q$ has degree $N$ in $H$, and~\eqref{eq:nh-d3-budget} becomes
$r\le N-2$. For any missing edge $uv$ inside $Q$, at most $r+1$
missing edges are counted in the sum of the missing degrees of
$u,v$: the edge $uv$ is counted twice and all other missing edges
at most once. Thus $d_G(u)+d_G(v)\ge2N-r-1$.
If $r\le N-3$, this sum is at least $n$, so closure completes $Q$.
Choose two neighbors of $x$ in $A$ and two neighbors of $y$ in $B$.
The corresponding two disjoint edges extend to a spanning cycle of
$Q$; subdividing them by $x$ and $y$ gives a Hamilton cycle in the
closure. This contradicts the closure theorem. Therefore $r=N-2$.
Moreover, no missing edge inside $Q$ satisfies the closure condition:
adding one would leave at most $N-3$ missing edges and yield the same
contradiction.

Let $F$ consist of the edges of $H$ absent from $G$. All $xA$ edges
are present by the definition of distance layers, so every edge of
$F$ lies in $Q$ or joins $y$ to $B$. For $uv\in E(F[Q])$, failure of
the closure condition and the preceding missing-degree count imply
\[
N-1\le d_F(u)+d_F(v)\le r+1=N-1.
\]
Consequently every edge of $F$ meets $\{u,v\}$. The graph $F[Q]$
has an edge, since otherwise the preceding clique argument would
make $G$ Hamiltonian.

It follows that $F$ is either a star with center in $Q$ or a triangle
contained in $Q$. Here are the details. The edges of $F[Q]$ are
pairwise intersecting. If they contain a triangle, an edge meeting
all three of its edges must be one of those three edges. If there
is no triangle but there are at least two edges, write two of them
as $uv,uw$. Every further edge must contain $u$, since otherwise
it would have to be $vw$, forming a triangle. A missing $yB$ edge
must also meet both $uv$ and $uw$, so it contains $u$. Finally, if
$uv$ is the only edge of $F[Q]$, all other edges of $F$ belong to
$\{yu,yv\}$. Since $N\ge5$ and $r=N-2$, all three edges must
occur and $N=5$. Then $u,v\in B$ and $d_G(y)=b-2\ge2$, which
contradicts $a+b=5$ and $a\ge2$.

Suppose first that $F$ is a star with center $v\in Q$. Since all
$r=N-2$ missing edges are incident with $v$, we have $d_G(v)=2$,
and $K=Q\setminus\{v\}$ is a clique. If $v$ is adjacent to one of
$x,y$, interchange their names and those of $A,B$ if necessary so
that $N(v)=\{x,w\}$. Let $P=N(x)\cap K$ and $R=N(y)\cap K$.
Because every missing edge is incident with $v$, these sets
partition $K$, with $|P|\ge1$ and $|R|\ge2$.
There is a vertex $u\in P\setminus\{w\}$: otherwise $P=\{w\}$
and deleting $w$ separates $\{x,v\}$ from the rest of the graph.
Choose distinct $p,q\in R$. The edges $wu,pq$ form a linear
forest in $K$. In a spanning cycle containing them, replace $wu$
by $wvxu$ and $pq$ by $pyq$. This gives a Hamilton cycle of $G$,
a contradiction.

We may therefore assume that $x,y,v$ are independent. Their
neighborhoods in $K$ are $P,R,\{p,q\}$, respectively, where $P,R$
partition $K$ and each has at least two vertices. If $p\in P$ and
$q\in R$, choose $p'\in P\setminus\{p\}$ and
$q'\in R\setminus\{q\}$. Extend the path $p' p q q'$ to a
spanning cycle of $K$, and subdivide its three edges by $x,v,y$,
respectively. If $p,q\in P$ and $|P|\ge3$, choose
$u\in P\setminus\{p,q\}$ and distinct $r,s\in R$. Extend the
linear forest with edges $pq,qu,rs$ to a spanning cycle and
subdivide those edges by $v,x,y$, respectively. The case
$p,q\in R$ is symmetric. Each construction gives a Hamilton
cycle. Thus $\{p,q\}=P$ with $|P|=2$, or
$\{p,q\}=R$ with $|R|=2$. In the first case $x,v$ are the two
independent vertices of $T_n$; in the second case they are $y,v$.
Therefore $G\cong T_n$.

Suppose next that $F$ is a triangle. Then $r=3$, $N=5$ and $n=7$.
After interchanging $x,y$ and $A,B$ if necessary, write
$A=\{a_1,a_2\}$ and $B=\{b_1,b_2,b_3\}$. The three vertices
incident with the missing edges form an independent set $I$.
If $I=B$, then $G=J_7$. Otherwise, relabeling inside $A$ and $B$
leaves two possibilities. For $I=\{a_1,b_1,b_2\}$, the cycle
$x a_1 b_3 b_1 y b_2 a_2 x$ is Hamiltonian. For
$I=\{a_1,a_2,b_1\}$, the cycle $x a_1 b_2 y b_1 b_3 a_2 x$
is Hamiltonian. Hence only $J_7$ remains.

\emph{Case 2: $c\ge2$.}
Let $h=(a-1)(c-2)$. Inequality~\eqref{eq:nh-d3-budget} is equivalent
to
\begin{equation}\label{eq:nh-d3-last-budget}
r\le b-1-h.
\end{equation}
The degrees in $H$ of vertices in $A$ and $B$ are $a+b$ and
$a+b+c-1$, respectively. A missing $AB$ edge therefore has degree
sum at least
\[
2a+2b+c-2-r\ge n+a-2+h\ge n.
\]
The same bound holds for a missing edge inside $B$, since its
endpoints have no smaller degrees in $H$. Closure fills all these
edges. If $a\ge3$, a missing edge inside $A$ has degree sum at
least $2a+2b-r-1\ge n+(a-2)(c-1)-1\ge n$, so closure fills these
edges as well. If $a=2$, its two vertices together with $x$ already
form a spanning path with both ends in $A$, regardless of their
possible internal edge. Thus in either case $A\cup\{x\}$ has
such a spanning path after these closure operations.

Let $r'$ be the number of missing edges remaining inside $B\cup C$.
If $r'\le b-2$, this induced subgraph, of order $m=b+c$, is
Hamilton-connected. Indeed, each nonadjacent pair has degree sum
at least $2m-3-r'\ge b+2c-1\ge m+1$, so its
Hamilton-connected closure is complete. Choose a spanning path
of $B\cup C$ with two distinct ends in $B$. The complete $AB$
join joins this path to the spanning path of $A\cup\{x\}$,
forming a Hamilton cycle. Since all earlier additions preserve
Hamiltonicity, this is impossible.

We must therefore have $r'\ge b-1$. Together with $r'\le r$ and
\eqref{eq:nh-d3-last-budget}, this forces $h=0$, $c=2$ and $r'=r=b-1$.
In particular no missing edge lies outside $B\cup C$, and none
was added inside it. Thus $A,B$ were already cliques, the $AB$
join was complete, and every missing edge has an end in
$C=\{z_1,z_2\}$.

If $z_1z_2\in E(G)$, each $z_i$ has a neighbor in $B$, by the
definition of distance layers. Their combined neighborhood in
$B$ contains at least two vertices; otherwise its only vertex
would be a cut vertex. We can therefore choose distinct vertices
$p\in N(z_1)\cap B$ and $q\in N(z_2)\cap B$. The path
$pz_1z_2q$ extends through the remaining vertices of the clique
$B$ to a spanning path of $B\cup C$ with both ends in $B$.
As above, this produces a Hamilton cycle.

Finally, suppose that $z_1z_2\notin E(G)$, and write
$R_i=N(z_i)\subseteq B$. The minimum degree is at least two, so
$|R_i|\ge2$. The missing-edge count
$1+(b-|R_1|)+(b-|R_2|)=r=b-1$ yields
$|R_1|+|R_2|=b+2$, and hence $|R_1\cap R_2|\ge2$.
If $b\ge3$, then $|R_1\cup R_2|\ge3$, since otherwise the sum
of their sizes would be at most four. Choose
$q\in R_1\cap R_2$ and distinct
$p\in R_1\setminus\{q\}$, $s\in R_2\setminus\{q\}$.
Such distinct choices exist because both latter sets are nonempty
and their union has at least two vertices. The path $pz_1qz_2s$
extends through the remaining clique $B$, again producing the
required spanning path. Thus $b=2$ and $R_1=R_2=B$.
Now $C$ is the independent pair of $T_n$, $B$ its common
neighborhood, $A$ the remaining clique and $x$ the last vertex.
Hence $G\cong T_n$.

Every nonhamiltonian possibility is one of the stated graphs,
and each has exactly $\binom{n-2}{2}+2$ edges. This proves both
the bound and the equality statement.
\end{proof}

\subsection{Diameter at least four}
Throughout this subsection, $d\ge4$ and $q=n-2d\ge1$. We first define
the two families that occur in the equality statement.
\begin{enumerate}
\item[$\mathcal A(n,d)$.] Both end parts are $K_1$. Choose
$i\in\{2,\ldots,d-2\}$, let $F_i=I_3$, and let every other
internal part initially be $K_2$. Distribute the remaining $q-1$
vertices over one part or two consecutive parts, replacing those
parts by larger cliques. The chosen positions must belong to
$\{2,\ldots,d-2\}\setminus\{i-1,i,i+1\}$.
For $q=1$ there are no remaining vertices to distribute.
\item[$\mathcal B(n,d)$.] Start with a complete chain on $n-1$
vertices, whose end parts are $K_1$ and whose internal parts have
order at least two. Its $q-1$ surplus vertices are distributed over
one part or two consecutive parts among positions $2,\ldots,d-2$.
Add one new vertex whose neighborhood is exactly one of the
internal parts of order two.
\end{enumerate}
Different choices in these descriptions may produce isomorphic graphs.

\begin{theorem}\label{thm:nh-large}
Let $d\ge4$ and $n\ge2d+1$, and put $q=n-2d$. Then
\[
 M(n,d)=5d-7+\frac{q(q+9)}2-\varepsilon,
 \qquad
 \varepsilon=
 \begin{cases}
 1,&d\in\{4,5\}\text{ and }q\ge2,\\
 0,&\text{otherwise}.
 \end{cases}
\]
\Needspace{13\baselineskip}
When $q=1$ or $d\ge6$, the equality graphs are exactly
$\mathcal A(n,d)$.
When $d\in\{4,5\}$ and $q\ge2$, the equality graphs are exactly
$\mathcal B(n,d)$ and the applicable graphs in the following table.
\[
\begin{array}{c|c|l}
d&q&\text{Additional equality graphs}\\\hline
4&2&\mathcal C(K_1,K_2,K_2\cup2K_1,K_2,K_1)\\
4&3&\mathcal C(K_1,K_2,K_{1,4},K_2,K_1)\\
5&q\ge2&\mathcal C(K_1,I_3,K_2,K_{q+1},K_2,K_1)\\
5&2&\mathcal C(K_1,K_2,K_2\cup2K_1,K_2,K_2,K_1)\\
5&2&\mathcal C(K_1,K_3,K_2,I_3,K_2,K_1)\\
5&3&\mathcal C(K_1,K_2,K_{1,4},K_2,K_2,K_1)\\
5&3&\mathcal C(K_1,K_2,I_4,K_3,K_2,K_1)
\end{array}
\]
\end{theorem}

We prove the theorem in the remainder of this subsection.

We use the notation of Lemma~\ref{lem:layers}, and write
$h=h_2(n,d)$, $P=P_2$, and $\Delta=h-e(G)=r+P$.
Here a missing edge means an edge of $H$ absent from $G$.
A complete chain with internal parts of order at least two is
Hamiltonian. Indeed, partition each internal clique into two
nonempty paths. Join one path from each part in their layer order,
and do the same with the other paths. The two resulting paths have
disjoint interiors and can be joined through the end parts. If an
end part has more than one vertex, traverse its clique between the
two incident paths. Consequently $r\ge1$ for every nonhamiltonian
graph considered here.
If $a_d\ge1$, the products involving $a_d$ give
\[
P-q\ge a_1+2a_d+(a_d-1)\sum_{j=1}^{d-2}a_j\ge2,
\qquad\Delta\ge q+3.
\]

\begin{lemma}\label{lem:cycle}
Suppose both end layers are singletons. Choose a longest cycle $C$
through their vertices. If $v\in D_i\setminus V(C)$, let
$b=|N_H(v)\setminus V(C)|$ and
$\ell_i=a_{i-1}+a_i+a_{i+1}$, with $a_0=a_d=0$. Then
\begin{equation}\label{eq:cycle-local}
a_i\ge1,\qquad r\ge\ell_i+2+b,\qquad
\Delta\ge q+2+b+a_1+a_{d-1}.
\end{equation}
\end{lemma}
\begin{proof}
By Menger's theorem, the two end vertices lie on a common cycle.
Each of the two arcs between them meets every internal layer, so
$|D_j\cap V(C)|\ge2$ for $1\le j\le d-1$. Hence $a_i\ge1$.
For any vertex $w\in D_j\setminus V(C)$, choose the boundary between
$D_j$ and $D_{j+1}$ if $j<d-1$, and the boundary between $D_{j-1}$
and $D_j$ otherwise. Both ends of every edge across this boundary
belong to $N_H(w)$. Each end-to-end arc of $C$ contains such an edge.
The two ends of that edge cannot both be adjacent to $w$ in $G$,
since then $w$ could be inserted into $C$. The two arcs have distinct
internal vertices. Thus $w$ has at least two distinct edges to $C$
that belong to $H$ but not to $G$.

Let $S=N_G(v)\cap V(C)$, and let $t$ be the number of edges in
$E(H)\setminus E(G)$ from $v$ to $C$. Orient $C$, and denote the
successor of a vertex $u$ by $u^+$. The set $S^+\cup\{v\}$ is
independent in $G$. Indeed, $vu^+$ would allow the replacement of
$uu^+$ by $uvu^+$. For distinct $u,w\in S$, an edge $u^+w^+$
would give the longer cycle that starts with $vu$, follows $C$
backwards to $w^+$, uses $w^+u^+$, follows $C$ forwards to $w$,
and returns to $v$.

The following three collections of edges in $E(H)\setminus E(G)$
are disjoint: the $t$ edges from $v$ to $C$, two edges from each of
the $b$ vertices in $N_H(v)\setminus V(C)$ to $C$, and the edges
of $H[S^+]$. If $2\le i\le d-2$, the successors lie in the five
layers from $D_{i-2}$ to $D_{i+2}$. Partition these layers into the
three cliques
\begin{equation}\label{eq:nh-successor-cliques}
D_{i-2}\cup D_{i-1},\qquad D_i\cup D_{i+1},\qquad D_{i+2}.
\end{equation}
For each of the three intersection sizes, use
$\binom{s}{2}\ge s-1$. Since $|S|=d_H(v)-b-t$ and
$d_H(v)=\ell_i+5$, this yields
\[
r\ge t+2b+e_H(S^+)\ge t+2b+|S|-3
  =\ell_i+2+b.
\]
If $i=1$, the two cliques $D_0\cup D_1$ and $D_2\cup D_3$
cover the successors, and $d_H(v)=\ell_i+4$. The same calculation
with two cliques proves the asserted bound. The case $i=d-1$
follows by reversing the layer order.

Finally, for every $j$ with $|j-i|\ge2$, the term $a_i a_j$ in
$P$ is at least $a_j$. Their sum is $q-\ell_i$. Thus
$P\ge a_1+a_{d-1}+q-\ell_i$, which proves the last inequality.
\end{proof}

Combining the singleton and nonsingleton end cases gives
$e(G)\le h-q-2$.
The next equality argument also identifies exactly when this bound
must be reduced by one.
\begin{lemma}\label{lem:nh-rigidity}
Let $d\ge4$, $q=n-2d\ge1$, and let $H$ be a complete chain of order
$n$ with singleton end parts and internal parts of order at least two.
Here $h_2(n,d)=5d-5+q(q+11)/2$. Every $2$-connected nonhamiltonian
spanning subgraph $G$ of $H$ satisfies
\[
 e(G)\le h_2(n,d)-q-2=5d-7+\frac{q(q+9)}2.
\]
Equality holds precisely for $G\in\mathcal A(n,d)$, with the given
parts providing the defining representation of that family.
\end{lemma}
\begin{proof}
The deficit bound follows from the layer identity and longest-cycle
lemma, which use only the prescribed chain structure. Assume equality,
so $h_2(n,d)-e(G)=q+2$. Choose
a longest cycle $C$ through the two end vertices, and choose
$v\in D_i\setminus V(C)$.
Equality in~\eqref{eq:cycle-local} gives
\[
 a_1=a_{d-1}=0,\qquad b=|N_H(v)\setminus V(C)|=0,
 \qquad r=\ell_i+2,\qquad P_2=q-\ell_i.
\]
In particular, $2\le i\le d-2$. All inequalities in the missing-edge
count are equalities. Write $S=N_G(v)\cap V(C)$, orient $C$, and denote
successors by $S^+$. Every missing edge is either incident with $v$
or is an edge of $H[S^+]$. Indeed, the count of these two disjoint
sets already equals $r$. Any other vertex outside $C$ would have two
missing edges to $C$, neither belonging to these sets. Hence $v$ is
the only vertex outside $C$.

The three-clique count for $S^+$ is also exact. Equality in
$\binom{s}{2}\ge s-1$ holds exactly when $s\in\{1,2\}$, so
each of the three cliques in~\eqref{eq:nh-successor-cliques}
contains one or two vertices of $S^+$. There are no $H$-edges
between these three intersections. The third intersection lies in
$D_{i+2}$, so the second has no vertex in $D_{i+1}$ and lies in
$D_i$. Since that second intersection is nonempty, the first has
no vertex in $D_{i-1}$ and lies in $D_{i-2}$. It follows that all missing edges of $G-v$ lie within
these three layers, with at most one in each. Moreover, the predecessor
of a vertex in $S^+\cap D_{i-2}$ lies in $D_{i-1}$, and the predecessor
of a vertex in $S^+\cap D_{i+2}$ lies in $D_{i+1}$. Thus $v$ has a
neighbor on each side of its own layer.

We record the elementary path construction needed here. A clique
of order at least two with at most one edge deleted can be partitioned
into two nonempty paths. Moreover, any two distinct vertices can be
chosen as one endpoint of each path: start with these two singleton
paths, and append each remaining vertex to a free endpoint. It is
nonadjacent to at most one of the two free endpoints, so at least one
extension is possible. The initially chosen endpoints are retained.
Since all joins in $G-v$ are complete, such pairs of paths can be
joined across consecutive layers, with the two end vertices closing
them into a cycle.

Suppose that $G[D_i-v]$ has a spanning path. Choose a neighbor of
$v$ in each neighboring layer, and use $v$ between these neighbors
on one of the two paths through the chain. Use the spanning path of
$D_i-v$ on the other. In every remaining layer, choose the two paths
as in the preceding paragraph, beginning with the prescribed
neighbors when necessary. This gives a Hamilton cycle. Hence
$G[D_i-v]$ has no spanning path. It is a clique with at most one
edge deleted, and has at least two vertices. The only such graph
without a spanning path consists of two nonadjacent vertices,
say $u,w$. Thus $a_i=1$. The missing edge $uw$ belongs to
$H[S^+]$, and the independence of $S^+\cup\{v\}$ implies that
$D_i$ is an independent triple.

If $|D_{i-1}|\ge3$, choose a neighbor $l_1$ of $v$ in $D_{i-1}$,
two further vertices $l_2,z$ there, and a neighbor $r_1$ of $v$ in
$D_{i+1}$. One path uses $l_1vr_1$. A disjoint path traverses the
clique $D_{i-1}\setminus\{l_1,z\}$, ending at $l_2$, and then
uses $l_2uzw$ before entering a vertex of $D_{i+1}\setminus\{r_1\}$.
These two paths cover $D_{i-1}\cup D_i$; the unused vertices of
$D_{i+1}$ can be appended to the second path. Every required edge
is present, because no missing edge of $G-v$ lies in either
neighboring layer or in a join. Complete the two paths through the
preceding and following layers as above, obtaining a Hamilton cycle.
This contradiction proves $|D_{i-1}|=2$. The reversed argument
proves $|D_{i+1}|=2$. Therefore $\ell_i=1$ and $r=3$, so the
three edges inside $D_i$ are the only edges of $H$ absent from $G$.

Finally, $P_2=q-1$. The products involving $a_i=1$ already
sum to $q-1$. Every other product between nonconsecutive surplus
layers must therefore vanish. The remaining positive $a_j$ occur
in one layer or two consecutive layers; the vanishing boundary
surpluses and the two zero neighboring surpluses give exactly the
stated index restrictions.

Conversely, deleting any one vertex from a described graph leaves
every internal layer nonempty and the remaining vertices connected.
Thus the graph is $2$-connected. Vertices in different layers are joined
by a path passing once through each intermediate layer, and two
vertices in one layer are at distance at most two. The two end vertices
are at distance $d$, so the diameter is exactly $d$. Removing the four vertices of $D_{i-1}\cup D_{i+1}$ leaves
five components: the three isolated middle vertices and the two
nonempty end segments. It is therefore nonhamiltonian. It satisfies $P_2=q-1$ and has precisely three missing edges,
which gives the stated size.
\end{proof}

The family $\mathcal A(n,d)$ is nonempty for every $d\ge4$ when $q=1$, and for every
$d\ge6$ and $q\ge1$. When $d\in\{4,5\}$ and $q\ge2$, there is
no allowed location for the remaining surplus. Thus the equality
classification itself gives the extra edge in the upper bound for
these two diameters.

\begin{proof}[Edge bound and sharpness in Theorem~\ref{thm:nh-large}]

Lemma~\ref{lem:nh-rigidity} proves the formula
and the complete characterization when $q=1$ or $d\ge6$.
For $d\in\{4,5\}$ and $q\ge2$, that equality family is empty,
so the deficit is at least $q+3$.

Every graph in $\mathcal B(n,d)$ attains this latter bound: its
complete chain on $n-1$ vertices has $h_2(n-1,d)$ edges, and adding
the new vertex gives
\[
 h_2(n-1,d)+2=h_2(n,d)-q-3.
\]
Removing the two vertices used as its neighborhood leaves the new
vertex and the two nonempty end segments as three components.
The graph is therefore nonhamiltonian. Adding a vertex with two
neighbors preserves $2$-connectivity, since after any single-vertex
deletion the new vertex, if present, retains a neighbor in the connected
old graph, and the distance from the new
vertex to any old vertex is at most
$1+\max\{j,d-j\}\le d$, where $j$ is the chosen internal position.
The new vertex cannot shorten an old distance: any passage through it
can be replaced by an edge inside its two-vertex neighborhood. Thus
the old diametral endpoints remain at distance $d$.

The graphs in the table are also $2$-connected and have diameter
$d$, since all consecutive joins are complete and every internal
part has at least two vertices. For a part $K_2\cup2K_1$, deleting
its two neighboring parts leaves five components after deleting
four vertices. For a part $K_{1,4}$, delete its center as well:
this leaves six components after deleting five vertices.
For the boundary part $I_3$, deleting its two neighboring parts
leaves four components after deleting three vertices.
For the interior $I_3$ in the exceptional $q=2$ row, the corresponding
numbers are five components and four deleted vertices.
Finally, the $I_4$ row gives six components after deleting its two
neighboring parts, whose orders are two and three. Each graph is
therefore nonhamiltonian. For the rows in their displayed order, the pairs $(r,P)$ are
$(5,0)$, $(6,0)$, $(3,q)$, $(5,0)$, $(3,2)$, $(6,0)$, and
$(6,0)$, respectively. Thus every row has deficit $q+3$.

\end{proof}
\begin{lemma}\label{lem:nh-chain-paths}
Let $H=\mathcal C(K_1,K_{s_1},\ldots,K_{s_{d-1}},K_1)$, where
$s_i\ge2$. For distinct vertices $p,q$, there is a spanning
$p$--$q$ path if and only if $\{p,q\}$ is not an entire internal
part of order two.
\end{lemma}
\begin{proof}
If $\{p,q\}$ is such a part, then $H-\{p,q\}$ is disconnected.
Deleting the two endpoints of a spanning $p$--$q$ path would leave
a spanning path of that disconnected graph, a contradiction.

For the converse, first suppose $p\in D_i,q\in D_j$ with $i<j$.
Starting at $p$, make a left excursion: split each part strictly
between $D_0$ and $D_i$ into two nonempty paths, follow the first path in each part
to the first singleton, and return through the second paths to a vertex
of $D_i\setminus\{p\}$. Traverse the remaining vertices of $D_i$,
then all parts strictly between $D_i$ and $D_j$, as a single path.
Traverse $D_j\setminus\{q\}$, and then make the analogous right
excursion through the final singleton, ending at $q$. If $p$ or
$q$ is an end singleton, omit the corresponding excursion and
the empty remainder of its part. Every join used is complete,
and the construction visits each vertex exactly once.

If $p,q$ lie in the same part, that part has at least three vertices.
Choose $u$ in it other than $p,q$. Make the left excursion from
$p$ back to $u$, traverse all still unused vertices of the part except
$q$, and make the right excursion from the last of these vertices
back to $q$. This is again a spanning path.
\end{proof}

\begin{corollary}
Let $H$ be as above, and add a new vertex $v$ with two distinct
neighbors $p,q\in V(H)$. The resulting graph is nonhamiltonian
if and only if $\{p,q\}$ is an entire internal part of order two.
\end{corollary}
\begin{proof}
A Hamilton cycle through $v$ exists exactly when $H$ has a
spanning $p$--$q$ path. Apply the lemma.
\end{proof}
\begin{lemma}\label{lem:nh-nonsingleton}
Let $d\in\{4,5\}$ and $q\ge2$. Suppose that $G$ is an extremal
$2$-connected nonhamiltonian graph, with distance layers from a diametral vertex as above,
and $a_d\ge1$. Then $a_d=1$, $a_1=a_{d-1}=0$, and all remaining
surplus lies in one layer or two consecutive layers among
$D_2,\ldots,D_{d-2}$. Every allowable edge is present except the
edge within $D_d$.
\end{lemma}
\begin{proof}
The inequality $P_2\ge q+2$, together with $r\ge1$ and
$r+P_2=q+3$, gives $r=1$ and $P_2=q+2$.
The proof of that inequality forces $a_d=1$. For this value,
\[
 P_2-q=2+a_1+
 \sum_{\substack{1\le j<k\le d-1\\k-j\ge2}}a_ja_k.
\]
Hence $a_1=0$ and all positive internal surpluses are in consecutive
layers.

A complete chain with two vertices in its last layer remains
Hamiltonian after deleting a single edge, except when that edge is
the last-layer edge and the penultimate layer has size two.
Here is a direct verification. A missing edge inside an internal layer
causes no problem because that layer can still be partitioned into two
nonempty paths. A missing edge across a join can be avoided when
matching the ends of the two paths: a complete bipartite graph on two
chosen vertices on each side, with at most one edge missing, has a
perfect matching. The same observation handles a missing edge from
the penultimate layer to the last layer. A missing edge incident with
the first vertex is excluded by $2$-connectivity, since $a_1=0$.
If the last-layer edge is missing and the penultimate layer has at
least three vertices, the path $z_1uz_2wz_3$, where $u,w$ are the two
last vertices, can be extended through that penultimate clique and
joined to the two preceding paths. It again gives a Hamilton cycle.
Thus only the asserted exception is possible. In that exception,
removing the penultimate pair leaves three components, so the graph
is indeed nonhamiltonian.
\end{proof}

\begin{lemma}\label{lem:nh-boundary}
Let $d\in\{4,5\}$, $q\ge2$, and let $G$ be an extremal graph whose
end layers are singletons and $a_1+a_{d-1}=1$.
There are no such graphs for $d=4$. For $d=5$, up to reversing the
layers, exactly the following three forms occur:
\begin{enumerate}
\item the layer sizes are $(1,3,2,q+1,2,1)$, the first internal
layer is an independent triple, and all other allowable edges are
present;
\item $q=2$, the layer sizes are $(1,3,2,3,2,1)$, the third internal
layer is an independent triple, and all other allowable edges are
present;
\item the layer sizes are $(1,3,2,q+1,2,1)$, the first internal
layer induces $K_2\cup K_1$, and its isolated vertex is not adjacent
to the first endpoint; all other allowable edges are present.
\end{enumerate}
\end{lemma}
\begin{proof}
Reverse the layer order if needed so that $a_1=1$ and $a_{d-1}=0$.
The strengthened longest-cycle deficit inequality is now exact.
Thus the chosen cycle omits exactly one vertex $v\in D_i$, and
\[
 r=\ell_i+2,\qquad P_2=1+q-\ell_i.
\]
As in Lemma~\ref{lem:nh-rigidity}, every missing edge is incident
with $v$ or lies in its successor set, and every clique-count inequality
is exact.

First suppose $i$ is internal, that is, $2\le i\le d-2$.
The argument using two paths in Lemma~\ref{lem:nh-rigidity} applies here: it forces $D_i$ to be an independent triple, its two
neighboring layers to have size two, and all other allowable edges
to be present. For $d=4$ this contradicts $|D_1|=3$. For $d=5$, the
choice $i=2$ gives the same contradiction; the choice $i=3$ forces
$a_2=0,a_3=1$, hence $q=2$, and gives the second listed graph.

The vertex $v$ cannot lie in $D_{d-1}$, since $a_{d-1}=0$
and the cycle already contains two vertices of that layer.
It remains to consider $v\in D_1$. Write $D_0=\{x\}$,
$D_1=\{v,u,w\}$, and $D_2=B$.
The cycle uses both edges $xu,xw$. Notice that reversing the layers
does not imply $xv\in E(G)$: that edge may be absent when $D_1$
was the last internal distance layer. We first treat $xv\in E(G)$.
The two clique parts in the boundary successor count are
$D_0\cup D_1$ and $D_2\cup D_3$. Since $xv$ is present, the first
part contains a vertex of $D_1$. Exactness and the absence of edges
between the parts force the second part into $D_3$. The first part
cannot contain $x$, since $x$ is adjacent to all of $D_1$.
Consequently the only possible missing edges not incident with $v$
are $uw$ and at most one edge inside $D_3$.

Orient the cycle as $u,x,w,\ldots,u$. Since its successor set lies
in $D_1\cup D_3$, the vertex $v$ is adjacent to neither $u$ nor $w$:
the edge $vu$ would put $x$ in that set, and $vw$ would put the
successor of $w$, which lies in $D_2$, in that set. The second
successor part is nonempty, so $v$ has a neighbor in $B$.

If $uw$ is present, use $xv$ on one path and $xwu$ on the other.
The two paths can be extended through distinct vertices of $B$,
the clique $D_3$ with at most one missing edge, and the remaining
layers, to form a Hamilton cycle. Thus $uw$ is missing and $D_1$
is an independent triple. If $|B|\ge3$, choose $b_1\in N(v)\cap B$
and distinct $b_2,b_3\in B\setminus\{b_1\}$. One end-to-end
path begins $xvb_1$, and the other begins $xwb_3ub_2$.
All unused vertices of $B$ may be placed on the second path.
The subsequent layers can be split between these paths; a clique
with one missing edge still admits the required two-path partition.
This gives a Hamilton cycle again. We conclude that $|B|=2$.

For $d=4$ we have $|B|=q+1\ge3$, so this is impossible.
For $d=5$, it gives $a_2=0$ and $a_3=q-1$. If
$s=|N(v)\cap B|$, the missing edges incident with $v$ number $4-s$.
Since $r=3$ and $uw$ is also missing, we obtain $s=2$ and no other
missing edge. This is the first listed graph.

Now suppose $xv\notin E(G)$, and again orient the cycle as
$u,x,w,\ldots,u$. Each successor part contains one or two vertices.
Since both $xu$ and $xw$ are present, its first part either is
$\{x\}$ or is contained in $\{u,w\}$.
In the latter case the second part lies in $D_3$. The successors of
$u,w$ are respectively $x$ and a vertex of $B$, so neither $u$ nor
$w$ is adjacent to $v$. Thus $N_G(v)\subseteq B$. The only possible
missing edges of $G-v$ are $uw$ and at most one edge in $D_3$.
If $|B|\ge3$, choose two neighbors of $v$ in $B$ and a third
vertex of $B$. The construction using two paths in $G-v$ may
be chosen to use the edge between those two neighbors on one
path and to place the third vertex on the other. Inserting $v$
in this edge gives a Hamilton cycle of $G$. Hence $|B|=2$.
The equality $r=\ell_1+2$ then gives $r=3$, so exactly the three
edges from $v$ to $x,u,w$ are missing. Again $d=4$ is impossible,
since then $|B|=q+1\ge3$. For $d=5$, this is the third listed graph.

Finally, if the first successor part is $\{x\}$, then $uv$ is
present. There is at most one missing edge in $G-v$, contained
in $B\cup D_3$. Also $v$ has a neighbor $b\in B$: the case
$xv\notin E(G)$ is possible only after reversing the original distance
layers, in which $B$ is the layer immediately preceding $v$.
Use $xuvb$ to start one path and $xw$ to start the other, entering
any other vertex of $B$. The two paths can cover $B\cup D_3$ and
end at two distinct vertices of $D_3$, even if its induced clique
has one edge missing. To verify this elementary assertion, start
with two disjoint edges joining the two prescribed vertices of $B$
to two vertices of $D_3$, choosing the matching to avoid the missing
edge, and insert each remaining vertex into a path edge not incident
with its sole possible nonneighbor. Each of the two paths has an edge,
and at least one of them avoids that possible nonneighbor, so every
such insertion is possible. The two paths then continue
to the other endpoint, giving a Hamilton cycle, a contradiction.

All listed graphs are $2$-connected and have diameter five.
For the first, deleting $D_0\cup D_2$, of size three, leaves four
components. For the second, deleting $D_2\cup D_4$, of size four,
leaves five components. For the third, deleting $D_2$ leaves three
components. Thus all three are nonhamiltonian and attain
the claimed maximum.
\end{proof}

\begin{lemma}\label{lem:nh-d4-central}
Let $H$ be the complete chain with layers $\{x\},L,B,R,\{y\}$, where
$|L|=|R|=2$ and $|B|=k\ge4$. Suppose that $G$ is a $2$-connected
nonhamiltonian spanning subgraph of $H$ with diameter four and exactly
$k+1$ missing allowable edges. Up to reversing the layers, precisely
one of the following holds:
\begin{enumerate}
\item A vertex $v\in B$ has $N_G(v)=L$, and every allowable edge not
incident with $v$ is present.
\item $k=4$, $G[B]=K_2\cup2K_1$, and every allowable edge outside $B$
is present.
\item $k=5$, $G[B]=K_{1,4}$, and every allowable edge outside $B$
is present.
\end{enumerate}
Conversely, each listed graph has the stated properties.
\end{lemma}
\begin{proof}
Here $n=k+6$ and $q=k-2$. The size of $G$ is the diameter-four
maximum already established. Adding a missing allowable edge preserves
$2$-connectivity and diameter four, because the distance between $x$
and $y$ remains four. It must therefore make the graph Hamiltonian.
Consequently, every missing allowable pair has degree sum at most
$n-1$. The four edges at $x,y$ are present by $2$-connectivity.
The edges within $L$ and $R$ are also present: a Hamilton cycle must
use both edges at each of $x,y$, and hence cannot use an edge within
$L$ or $R$. Adding either such edge would not create a Hamilton cycle.

We will construct Hamilton cycles by finding two disjoint paths whose
ends are the four vertices of $L\cup R$, each with one end in each
of $L,R$, and which together cover $L\cup B\cup R$. The edges at
$x,y$ then join these paths into a Hamilton cycle.

Choose a longest cycle $C$ through $x,y$. It contains $L\cup R$,
so its omitted vertices all lie in $B$. For any omitted vertex $v$,
Lemma~\ref{lem:cycle} gives $q+3\ge q+2+|B\setminus C|-1$.
Thus at most two vertices are omitted. Suppose that they are $v,w$.
Equality holds throughout that lemma's missing-edge count. Applying
the count to $v$ forces exactly two missing edges from $w$ to $C$;
applying it to $w$ gives exactly two from $v$ to $C$. The edge $vw$
is present, since a missing edge between the omitted vertices is not
counted and would make the inequality strict. Every other missing
edge lies within the successor set
$T=(N_G(v)\cap C)^+$. Equality in the three-clique count requires one
or two successors in each of its three parts and no edge between
those parts. These parts consequently lie in $\{x\},B,\{y\}$.
Since $|T|=(k+3)-1-2=k$, we have $k\le4$, and hence $k=4$.
Write $B=\{v,w,u,z\}$. The sole remaining missing edge is $uz$.

If there is an edge between $\{v,w\}$ and $\{u,z\}$, combine it
with $vw$ to obtain a three-vertex path in $B$; use the remaining
vertex as a second path. One end of the first path belongs to
$\{v,w\}$ and has at least two neighbors in $L\cup R$, because it
has only two missing incident edges. Its other end and the singleton
path have all their neighbors in $L\cup R$. Attach the first end to
any of its neighbors, the other end to the opposite pair, and the
singleton to the two unused vertices of $L\cup R$. This produces a
Hamilton cycle. If no such edge exists, the four missing cross-edges
and $uz$ exhaust the missing edges. All joins to $L,R$ are complete,
and $vw$ and the singleton $u$ extend to a cycle omitting only $z$.
Both conclusions contradict the choice of $C$. Thus $C$ omits exactly
one vertex $v$.

Let $t$ count the missing edges incident with $v$, and let $m$ count
the remaining missing edges. Then $t+m=k+1$. Orient $C$ and let
$T=N_G(v)^+$. As in Lemma~\ref{lem:cycle}, $T\cup\{v\}$ is
independent. Since $d_H(v)=k+3$, we obtain
\begin{equation}\label{eq:nh-d4-small-fault-set}
 m=|T|-2,\qquad e_H(T)\le m.
\end{equation}
The set $T$ meets the complete graph on $\{x\}\cup L$ in at most
one vertex, and it meets $\{y\}$ in at most one vertex. If
$h=|T\cap(B\cup R)|$, then \eqref{eq:nh-d4-small-fault-set} implies
$\binom h2\le m\le h$. Hence $h\le3$ and $m\le3$.
When $m=3$, equality forces three vertices in $B\cup R$ and one
in each of the other two parts. The vertex $y\in T$ excludes $R$
from $T$, and the bound on the number of missing edges then excludes $L$. Thus the
three missing edges away from $v$ form a triangle in $B-v$.
When $m=2$, the same count forces two vertices in $B\cup R$ and
one in each other part. Again $y\in T$ excludes $R$, so at least
one missing edge lies inside $B-v$.

For a vertex $z$, let $f(z)$ denote the number of missing allowable
edges incident with $z$. The degree-sum bounds for missing pairs give
\begin{align}
 f(u)+f(w)&\ge k+1 &&(u,w\in B-v),\label{eq:nh-d4-bb}\\
 f(u)+f(l)&\ge k &&(u\in B-v,\ l\in L\cup R).\label{eq:nh-d4-port}
\end{align}
For either missing pair, the left side is at most $m+3$. Indeed,
the $m$ missing edges not incident with $v$ contribute at most $m+1$,
since only the pair itself is counted twice; the two possible missing
edges to $v$ contribute at most two. A missing edge inside $B-v$
therefore requires $m\ge k-2$, and a missing edge from $B-v$ to
$L\cup R$ requires $m\ge k-3$.

If $k\ge6$, no positive $m$ is possible: $m=2,3$ would require a
missing edge inside $B-v$, and $m=1$ would require a missing edge to
$L\cup R$, contrary to these inequalities. For $k=5$, only $m=0$
or $m=3$ remains. In the latter case, the three missing edges away
from $v$ form a triangle on vertices $u,w,z\in B-v$. Independence
of $T\cup\{v\}$ forces $vu,vw,vz$ to be missing. These six edges
exhaust the missing edges, so the fifth vertex of $B$ is the center
of a star $G[B]=K_{1,4}$.

Now suppose $k=4$ and $m>0$. The case $m=3$ is impossible: its
missing triangle lies in $T$, so $v$ is nonadjacent to all its three
vertices, whereas $t=k+1-m=2$.

If $m=2$, let $uw$ be a missing edge in $B-v$, and denote its third
vertex by $z$. Equality is necessary in
\eqref{eq:nh-d4-bb}, because $f(u)+f(w)\le m+3=5$. Thus $vu,vw$
are missing and the other missing edge away from $v$ meets $\{u,w\}$.
After interchanging $u,w$, it is either $uz$ or $ul$ with
$l\in L\cup R$. In the former case, \eqref{eq:nh-d4-bb} applied
to $uz$ forces $vz$ to be missing. The five missing edges then lie
inside $B$, and $G[B]=K_2\cup2K_1$.
In the latter case, reverse the layers if necessary so that $l\in L$.
The path $wzu$ has all edges to $L$ at its first end and all edges
to $R$ at its last end. The vertex $v$ has at most one missing edge
to $L\cup R$, because $vu,vw$ account for two of its three missing
edges. Choose one neighbor of $v$ in each of $L,R$, use them as the
ends of a path through $v$, and attach $wzu$ to the unused vertices
of $L,R$. This is a Hamilton cycle, a contradiction.

If $m=1$, \eqref{eq:nh-d4-bb} excludes a missing edge inside $B-v$.
The edges at $x,y$ and within $L,R$ are already known to be present.
Thus the sole missing edge away from $v$ joins $B-v$ to $L\cup R$;
write it as $ul$ for some
$u\in B-v$ and, after reflection, $l\in L$.
Equality in \eqref{eq:nh-d4-port} forces $vu,vl$ to be missing.
Write $L=\{l,l'\}$, $R=\{r,r'\}$ and $B-v=\{u,w,z\}$.
The vertex $v$ has exactly three neighbors among $w,z,l',r,r'$.
If neither $w$ nor $z$ is a neighbor, the two required paths are
$l'vr$ and $lwuzr'$. If exactly one is a neighbor, call it $w$.
When $l'$ is also a neighbor, interchange $r,r'$ so that $vr$ is
present and use $l'vwr'$ and $lzur$. When $l'$ is not a neighbor,
use $lwvr$ and $l'uzr'$. Finally, if both $w,z$ are neighbors,
there is exactly one neighbor in $L\cup R$. If it is $l'$, use
$l'vwr$ and $lzur'$; if it is $r$, use $lwvr$ and $l'uzr'$.
These cases exhaust the possibilities and all yield Hamilton cycles.

It follows that $m=0$, except for the two listed small graphs.
When $m=0$, the vertex $v$ has degree two and $G-v$ is a complete
chain with middle part of order $k-1\ge3$.
Lemma~\ref{lem:nh-chain-paths} shows that its two neighbors must be
$L$ or $R$; otherwise a spanning path between them, together with
$v$, would form a Hamilton cycle. This is the first family.

All listed graphs have the required number of missing edges.
Their complete consecutive joins imply $2$-connectivity and diameter
four; in the first family this also follows by viewing $v$ as a new
vertex with two neighbors in the complete chain $G-v$.
For the first family, deleting $L$ leaves three components.
For the second, deleting $L\cup R$ leaves five components.
For the third, deleting $L\cup R$ and the center of the star leaves
six components. In each case there are more remaining components
than deleted vertices, so the graph is nonhamiltonian.
\end{proof}

\begin{lemma}\label{lem:two-defect-colored-path}
Let $U,W$ partition the vertices of a complete graph of order $h\ge4$,
where $|U|\ge2$ and $|W|\ge1$, and delete at most two edges.
The resulting graph has a spanning path with one end in $U$ and one
in $W$, except when $h=4$, $|U|=3$, $|W|=1$, and the two deleted
edges join a vertex of $U$ to both other vertices of $U$.
\end{lemma}
\begin{proof}
For $h\ge6$, every missing pair has degree sum at least
$2h-5\ge h+1$, so Hamilton-connected closure makes the graph complete.
The same argument handles $h=5$ unless the two missing edges share
an end. In that case the graph consists of a complete graph on four
vertices and a vertex $z$ with two neighbors. For prescribed ends in
the complete graph, a spanning path exists unless they are exactly
the two neighbors of $z$: for every other pair, order the clique path
so that these neighbors are consecutive, and insert $z$ between them.
If $z$ is a prescribed end, start with a neighbor different from the
other end and then traverse the remaining clique vertices, ending at
that prescribed vertex. Since there are at least two $U$--$W$ pairs,
one is suitable.

For $h=4$, two disjoint missing edges leave a four-cycle. Some cycle
edge joins $U$ to $W$, and deleting that edge produces the desired
path. Two adjacent missing edges leave a triangle and a vertex of
degree one. Every spanning path starts at that vertex and ends at
one of its two nonneighbors. No such path has ends in different parts
exactly when these three vertices constitute $U$, which is the stated
exception. With one missing edge, the sole forbidden pair of spanning
path ends consists of the two common neighbors of its ends; at least
one of the other $U$--$W$ pairs is available. The complete graph
itself plainly has the required path.
\end{proof}

\begin{lemma}\label{lem:forest-one-forbidden-edge}
Let $F$ be a linear forest in a complete graph, with at least two
components containing edges. For every edge $e\notin E(F)$, there
is a spanning cycle containing $F$ and avoiding $e$.
\end{lemma}
\begin{proof}
Regard each path component of $F$ as an ordered block; isolated
vertices and vertices outside $F$ are single-vertex blocks. Order the blocks cyclically and join consecutive
ends. If the resulting cycle uses $e$ and an end of $e$ belongs to
a block with at least two vertices, reverse that block. This removes
$e$. When there are only two blocks, both contain edges, so their
attachment vertices at the two joins are distinct and the reversal
cannot recreate $e$ at the other join. When there are at least three
blocks, the two neighbors of the reversed block are different blocks,
which gives the same conclusion. If both ends of $e$ are singleton
blocks, place the two blocks containing edges between them in the
cyclic order. They are then nonconsecutive, so the resulting cycle
avoids $e$.
\end{proof}

\begin{lemma}\label{lem:nh-one-fault-insertion}
Consider a complete chain with layers $\{x\},L,A,B,R,\{y\}$, where
$|L|=|R|=2$, $|A|\ge2$, $|B|\ge2$, and $|A|+|B|\ge5$.
Delete at most one edge, other than an edge incident with $x,y$
or an edge inside $L,R$. Add a vertex $v$ with exactly three
neighbors, all in $L\cup A\cup B$. The resulting graph is Hamiltonian.
\end{lemma}
\begin{proof}
First suppose $v$ has neighbors $l\in L$ and $b\in B$.
We seek two disjoint paths joining $L$ to $R$, one through $v,b$
and the other covering $A\cup(B-b)$. If the deleted edge lies in
$A\cup B$, Lemma~\ref{lem:two-defect-colored-path} supplies a
spanning path of $A\cup(B-b)$ starting in $A$ and ending in $B-b$;
its exception requires two missing edges. All needed joins to $L,R$
are then present. If the deleted edge lies outside $A\cup B$,
choose the first vertex of the second path in $A$ to avoid a possible
missing edge from $L-l$, and order the remaining middle vertices
so that it ends in $B-b$. There are at least two choices in $A$.
Match $b$ and the last vertex of this path to the two vertices of
$R$: a $K_{2,2}$ with at most one deleted edge has a perfect matching.
The edges at $x,y$ close these paths into a Hamilton cycle.

For the other cases, write $Q=A\cup B$. We first construct a
spanning cycle in the complete graph on $Q$, requiring certain edges
that will later be replaced by paths through outside vertices.
If these required edges form a linear forest with at least two
components containing edges, Lemma~\ref{lem:forest-one-forbidden-edge}
ensures that the cycle avoids any deleted edge in $Q$ not among the
required edges. If the deleted edge is itself required, it causes no problem because its later
replacement does not use it.

Suppose $v$ has a neighbor in $L$ and none in $B$. Choose
$l\in N(v)\cap L$, $p\in N(v)\cap A$, and $q\in A-p$ so that
$l'q$ is present, where $L-l=\{l'\}$. Such a choice exists.
If $v$ has only one neighbor in $A$, it has both neighbors in $L$,
so we may choose $l$ to avoid the possible deleted edge at $q$.
If it has only one neighbor in $L$, it has two neighbors in $A$,
so we may choose $p,q$ to avoid that edge. Require $pq$ and an
edge $b_1b_2$ inside $B$; they are disjoint. Extend them to a spanning
cycle on $Q$ as above and replace them, respectively, by
\[
 pvlxl'q\quad\text{and}\quad b_1r_1yr_2b_2.
\]
The vertices $r_1,r_2$ can be assigned by a perfect matching that
avoids a possible missing edge from $B$ to $R$. The resulting cycle
is Hamiltonian.

Finally suppose $N(v)\cap L=\varnothing$. Choose two neighbors
$p,q\in Q$ either in different parts or in one part of order at
least three. This is possible because $v$ has three neighbors.
We can choose an edge inside $A$, an edge inside $B$, and $pq$
whose union consists of a three-vertex path and a disjoint edge.
Indeed, if $p,q$ lie in the same part, choose that part's additional
edge sharing exactly one end with $pq$. If they lie in different
parts, one part has at least three vertices; choose an edge in that
part avoiding its vertex in $\{p,q\}$ and an edge in the other
part incident with its vertex in $\{p,q\}$.
Denote the chosen edges inside $A,B$ by $a_1a_2,b_1b_2$.
Extend the three edges to a spanning cycle on $Q$ and replace
$a_1a_2$, $b_1b_2$, and $pq$, respectively, by
\[
 a_1l_1xl_2a_2,\qquad b_1r_1yr_2b_2,\qquad pvq.
\]
Choose the assignments of $l_1,l_2$ and $r_1,r_2$ by perfect matchings
to avoid any deleted edge at those joins. This is a Hamilton cycle.
\end{proof}

\begin{lemma}\label{lem:nh-d5-central}
Let $H$ be the complete chain with layers $\{x\},L,A,B,R,\{y\}$,
where $|L|=|R|=2$, $|A|=a\ge2$, $|B|=b\ge2$, and $a+b=k\ge6$.
A $2$-connected nonhamiltonian spanning
subgraph $G$ of $H$ with diameter five and exactly $k-1$ missing
allowable edges has one of the following forms, up to reversing
the layers:
\begin{enumerate}
\item All missing edges are incident with a middle vertex $v$.
The graph $G-v$ is a complete chain with every internal part of
order at least two, and $N_G(v)$ is an entire internal part of
order two in $G-v$.
\item $a=4$, $b=2$, and $G[A]=K_2\cup2K_1$.
\item $a=5$, $b=2$, and $G[A]=K_{1,4}$.
\item $a=4$, $b=3$, and $G[A]=I_4$.
\end{enumerate}
In the last three cases, every allowable edge outside $A$ is present.
Conversely, each listed graph has the stated properties.
\end{lemma}
\begin{proof}
Let $q=k-4$. The size is the sharp upper bound already
proved. Adding any missing allowable edge preserves connectivity
and diameter, so it must create a Hamilton cycle. The four edges
at $x,y$ are present by $2$-connectivity. The edges within $L,R$
are also present, because a Hamilton cycle would use both edges
at $x$ and both at $y$ and hence could not use either of these two
edges. As before, two disjoint paths covering $L\cup A\cup B\cup R$
and joining $L$ to $R$ suffice for a Hamilton cycle.

Choose a longest cycle $C$ containing $x,y$. Its omitted vertices
lie in the $H$-clique $A\cup B$. Lemma~\ref{lem:cycle} implies
that there are at most two. Suppose there are two, called $v,w$,
and reverse the layers if necessary so that $v\in A$.
Equality holds in the missing-edge count. Applied to $v$, it forces
exactly two missing edges from $w$ to $C$; applied to $w$, it forces
exactly two from $v$ to $C$. Also $vw$ is present, since this edge
is not included in the count. Every other missing edge lies in
$H[T]$, where $T=(N_G(v)\cap C)^+$.
Equality in the three-clique count places one or two vertices of
$T$ in each of $\{x\},A,R$, with no edges between these parts.
As the edge inside $R$ is present, $T$ has just one vertex in $R$.
Hence $|T|=(q+5)-1-2=q+2\le4$, so $q=2$.
Let $u,z$ be the two vertices of $T$ in $A$.
The sole missing edge away from $v,w$ is $uz$.

The graph $G-v$ consists of $C$ and a vertex $w$ with four neighbors
on $C$, so it is $2$-connected. It cannot be Hamiltonian, by the
choice of $C$. Its inherited complete chain has order eleven,
all internal parts have order at least two, and exactly three
allowable edges are missing. Lemma~\ref{lem:nh-rigidity}, with
$q=1$, says that these are the three edges of its unique internal
part of order three. If $w\in B$, then $a=b=3$, but $uz$ lies in
the part $A-v$ of order two, a contradiction. Thus $v,w\in A$,
$a=4$ and $b=2$. Applying the same argument to $G-w$ shows that
all five missing edges lie inside $A$, where only $vw$ is present.
The edge $vw$ and the singleton $u$ can then be extended through
distinct vertices of $B$ to two disjoint paths joining $L$ to $R$.
They form a cycle omitting only $z$, again a contradiction.

Thus $C$ omits exactly one vertex, say $v\in A$ after reflection.
Both $x$--$y$ arcs of $C$ meet $A$, so $|A-v|\ge2$.
Let $s=d_G(v)$ and let $m$ count the missing edges not incident
with $v$. Since $d_H(v)=k+1$, we have $m=s-2$.
For an orientation of $C$, the set $T=N_G(v)^+$ has size $s$, and
$T\cup\{v\}$ is independent. All its vertices lie in $\{x\}\cup L\cup A\cup B\cup R$.
It meets each of the complete graphs on $\{x\}\cup L$ and on $R$
in at most one vertex.
If $h=|T\cap(A\cup B)|$, it follows that
$\binom h2\le e_H(T)\le m=s-2\le h$.
Thus $h\le3$, $m\le3$, and $2\le s\le5$.

Suppose first that $s=5$. Then $m=3$, and $T$ consists of three
middle vertices and one vertex in each of the other two parts.
All three middle vertices belong to $A$, since any vertex in $B$
would contribute an additional edge to $T\cap R$. The first
vertex must be $x$, since a vertex of $L$ would contribute three
additional edges. Hence the missing edges away from $v$ are exactly
the triangle on three vertices $u_1,u_2,u_3\in A-v$.
The predecessors on $C$ of $x$ and of the vertex in $T\cap R$
show that $v$ has neighbors $l\in L$ and $b\in B$.
Use $lvbr$ as one path, with any $r\in R$.

To obtain the second path, write $a_0=|A|-4$ and $b_0=|B|-1$.
If $a_0\ge2$, choose two further vertices $w_1,w_2\in A-v$
and order $A-v$ as $u_1,w_1,u_2,w_2,u_3$ followed by its remaining vertices; this is
a spanning path, which can be followed by all vertices of $B-b$.
If $a_0=1$ and $b_0\ge2$, let $w$ be the fourth vertex of $A-v$
and choose distinct $b_1,b_2\in B-b$. The order
$u_1,w,u_2,b_1,u_3,b_2$, followed by the unused vertices of $B-b$,
has the same property. If $a_0=0$ and $b_0\ge3$, choose distinct
$b_1,b_2,b_3\in B-b$ and use $u_1,b_1,u_2,b_2,u_3,b_3$ followed by the unused vertices of $B-b$.
Each path starts in $A-v$ and ends in $B-b$, so it attaches to the
unused vertices of $L,R$ and yields a Hamilton cycle.
The remaining pairs $(a,b)$ are $(5,2),(4,2),(4,3)$.
The pair $(4,2)$ is impossible, since $v$ is nonadjacent to
$u_1,u_2,u_3$ and would have at most four neighbors.
For each of the other two pairs, it has exactly five possible
neighbors, so all of them are present. These give, respectively,
$G[A]=K_{1,4}$ with $b=2$ and $G[A]=I_4$ with $b=3$.

Next suppose $s=4$, so $m=2$. The count above forces $h=2$, and
$T$ meets both outside parts. Both middle vertices cannot lie in
$B$, because their mutual edge and their two edges to $T\cap R$
would already require three missing edges. If one lies in $B$, its edge to
$T\cap R$ and the middle edge use both missing edges, forcing
$T\cap(\{x\}\cup L)=\{x\}$. If both lie in $A$, a vertex of $L$
would contribute two further edges, so the same conclusion holds.
The predecessors again show that $v$ has neighbors $l\in L$ and
$b\in B$. We will use a path $lvbr$ for a suitable $r\in R$, and a second
path covering $U=A-v$ and $W=B-b$.

At least one of the two missing edges away from $v$ is a middle
edge. Suppose first that both are middle edges. All joins to $L,R$
are then present. Since $|U|+|W|=k-2\ge4$,
Lemma~\ref{lem:two-defect-colored-path} supplies a spanning path
from $U$ to $W$, except when $k=6$, $a=4$, $b=2$, and
$G[A-v]=K_2\cup K_1$. In this exception, write $A-v=\{u,w,z\}$
with sole edge $uw$. If $vz$ is present, use the paths $vz$ and
$uw$ inside $A$. If $vu$ or $vw$ is present, use a three-vertex
path starting at $v$ through $uw$, together with the singleton $z$.
In either case, attach the end $v$ to its neighbor $l\in L$ and
attach the other three ends through complete joins, assigning one
vertex of $B$ to each path before entering $R$. This yields a
Hamilton cycle. Thus $v$ has no neighbor in $A-v$. Its four
neighbors are all of $L\cup B$, and $G[A]=K_2\cup2K_1$.

If the second missing edge is outside the middle, it joins $L$
to $A-v$ or $B$ to $R$. A missing left join forbids at most one
choice of starting vertex in $U$. A missing right join can be avoided
by matching $b$ and the final vertex of the second path to $R$.
The graph on $U\cup W$ is complete with at most one missing edge.
For order at least five, its Hamilton-connected closure is complete,
so any prescribed pair of ends is possible. At order four, only
the pair of common neighbors of the missing edge can be forbidden.
There are at least two permitted $U$--$W$ pairs even after excluding
one starting vertex: either $|U|\ge3$ or $|W|\ge2$.
Thus a suitable spanning path exists in every case. The matching
to $R$ is possible because a $K_{2,2}$ minus at most one edge has
a perfect matching. Again we obtain a Hamilton cycle.

If $s=3$, then $G-v$ is a complete chain with one edge deleted.
Its middle parts $A-v,B$ have order at least two and total order
$k-1\ge5$. Lemma~\ref{lem:nh-one-fault-insertion} applies and
contradicts nonhamiltonicity.

Finally, if $s=2$, no missing edge lies away from $v$.
By Lemma~\ref{lem:nh-chain-paths}, the complete chain $G-v$ has a
spanning path between the neighbors of $v$ unless they form an entire
internal part of order two. Such a path would form a Hamilton cycle
with $v$. This proves precisely the first family.

For the converse, the first family is nonhamiltonian by
Lemma~\ref{lem:nh-chain-paths}. In the second family, deleting
$L\cup B$ leaves five components after four vertices have been
deleted. In the third, deleting $L\cup B$ and the star center leaves
six components after five deletions. In the fourth, deleting
$L\cup B$ leaves six components after five deletions. These graphs
are therefore nonhamiltonian. The complete joins imply
$2$-connectivity and diameter five; for the first family, adding
$v$ to the complete chain $G-v$ preserves $2$-connectivity and adds
no distance exceeding five. Counting the missing edges gives
$k-1$ in each case.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:nh-large}]
It remains to complete the equality classification for
$d\in\{4,5\}$ and $q\ge2$. Choose distance layers from a diametral vertex of an
extremal graph. If the last layer is not a singleton,
Lemma~\ref{lem:nh-nonsingleton} places the graph in $\mathcal B(n,d)$.
Otherwise both end layers are singletons, and Lemma~\ref{lem:cycle}
gives $a_1+a_{d-1}\le1$. When equality holds, Lemma~\ref{lem:nh-boundary} yields
the indicated independent-triple rows or a graph in
$\mathcal B(n,d)$. When $a_1=a_{d-1}=0$, the remaining surplus lies
in the central layer for $d=4$, or in the two consecutive central
layers for $d=5$. Lemmas~\ref{lem:nh-d4-central} and
\ref{lem:nh-d5-central} give exactly the remaining table rows and
the remaining members of $\mathcal B(n,d)$.
\end{proof}

\section[Maximum size of a 3-connected graph that is not Hamilton-connected]{Maximum size of a $3$-connected graph that is not Hamilton-connected}

Every internal distance layer has at least three vertices, so
$n\ge3(d-1)+2=3d-1$. In particular, for $d\ge5$, the assumption
$n\ge6$ alone does not ensure that such a graph exists.
We treat diameter two for $n\ge6$, diameter three for $n\ge8$,
diameter four for $n\ge21$, and all feasible orders for $d\ge5$.

\subsection[Diameter two (n at least 6)]{Diameter two: $n\ge6$}
\begin{theorem}\label{thm:hc-d2}
For $n\ge6$ and $t=\lfloor n/2\rfloor$,
\[
 N(n,2)=\max\left\{\binom{n-2}{2}+6,
                           \binom{n-t+1}{2}+t(t-1)\right\}.
\]
All extremal graphs are $K_k\vee(K_{n-2k+1}\cup(k-1)K_1)$, where
$k\in\{3,t\}$ and its edge count attains the displayed maximum.
\end{theorem}
\begin{proof}
The upper bound follows from Ho et al.~\cite{Ho}, since the minimum
degree is at least three. For equality, apply Lick's
degree criterion~\cite{Lick}: if the ordered degrees belong to a
graph that is not Hamilton-connected, some $3\le k\le t$ satisfies
$d_{k-1}\le k$ and $d_{n-k}\le n-k$.
Summing over blocks of sizes $k-1,n-2k+1,k$, with respective bounds
$k,n-k,n-1$, yields $e(G)\le\binom{n-k+1}{2}+k(k-1)$.
Strict convexity in $k$ forces an endpoint value for equality, and
every degree bound must be tight. The last $k$ vertices are universal,
the first $k-1$ vertices are adjacent precisely to them, and the
remaining $n-2k+1$ vertices form a clique. This is the stated graph.
It has diameter two, connectivity $k$ and the required edge count.
Deleting the universal $k$-clique leaves $k$ components, which excludes
Hamilton-connectedness. Thus every listed graph is extremal.
\end{proof}

\subsection[Diameter three (n at least 8)]{Diameter three: $n\ge8$}
\begin{theorem}\label{thm:hc-d3-equality}
Let $G$ be a $3$-connected graph of order $n\ge8$ and diameter three.
If $G$ is not Hamilton-connected, then
\[
 e(G)\le \binom{n-2}{2}+3.
\]
Equality holds precisely for $C(1,3^I,3,1)$ when $n=8$, and for
$C(2^I,3,n-6,1)$ when $n\ge9$.
\end{theorem}

\begin{proof}
Both graphs have the stated order and size. Their internal layers have
at least three vertices, so deleting at most two vertices leaves a
connected graph. Their first and last layers are at distance three,
and all other pairs are at distance at most three.
For $n\ge9$, deleting the second layer leaves three components. Thus
there is no spanning path whose two ends lie in that layer: deleting
its three vertices from such a path would leave at most two paths.
For $n=8$, deleting the third layer leaves $K_{1,3}$ and an isolated vertex.
At least two disjoint paths are needed to cover $K_{1,3}$, so again no
spanning path has both ends in the deleted layer.

We prove that every graph under consideration with
$e(G)\ge\mu:=\binom{n-2}{2}+3$ has one of these forms.
Throughout the proof, a missing edge is added only when its current
endpoint degree sum is at least $n+1$, as permitted by the
Bondy--Chv\'atal closure theorem~\cite{BC}.

We first record a consequence of completing a large clique. Suppose
$x,z$ have degree three and the graph on $V(G)\setminus\{x,z\}$ can
be completed to a clique by adding only edges within it. Then
\begin{equation}\label{eq:d3-false-twins}
 xz\notin E(G),\qquad N_G(x)=N_G(z),\qquad |N_G(x)|=3.
\end{equation}
To see this, let $S=N_G(x)\setminus\{z\}$ and
$T=N_G(z)\setminus\{x\}$. These sets have the same size. If they are
unequal, a vertex in $T\setminus S$ has degree $n-2$ after the clique
is completed, and can therefore be joined to $x$. Now $x$ has degree
four, while every clique vertex has degree at least $n-3$, so all
remaining edges from $x$ to the clique can be added. Each clique vertex
not adjacent to $z$ then has degree $n-2$, so all remaining edges at
$z$ can be added, including $xz$ if needed. This would make the closure
complete, a contradiction. Thus $S=T$. If $xz$ were an edge, their
common two-element neighborhood outside $\{x,z\}$ would be a vertex
cut. This proves \eqref{eq:d3-false-twins}.

Under \eqref{eq:d3-false-twins}, the original graph on
$V(G)\setminus\{x,z\}$ has at most three missing edges. Any two of its
vertices have distance at most two: for a nonadjacent pair to have no
common neighbor would require at least $n-3>3$ missing edges.
Also $x$ and $z$ are at distance two. A diametral pair therefore has
one end in $\{x,z\}$ and its other end $y$ in the remaining graph.
All three edges from $y$ to $S$ must be absent. These account for all
missing edges, so $e(G)=\mu$ and $G=C(2^I,3,n-6,1)$.
For $n=8$ this graph has a two-vertex cut, and is excluded by
$3$-connectivity.

We now use Lick's degree criterion~\cite{Lick}. For the ordered degrees
$d_1\le\cdots\le d_n$, it supplies an integer
$3\le k\le\lfloor n/2\rfloor$ with $d_{k-1}\le k$ and
$d_{n-k}\le n-k$. Accordingly, partition the vertices in degree order
into $L,W,U$, of sizes $k-1,n-2k+1,k$. Their degree bounds are
$k,n-k,n-1$, respectively. The sum $D$ of the differences between
these bounds and the actual degrees satisfies
\[
 D=2\bigl(f_n(k)-e(G)\bigr)\le2\bigl(f_n(k)-\mu\bigr),
 \qquad f_n(k)=\binom{n-k+1}{2}+k(k-1).
\]
If $a,b$ are at distance three, their neighborhoods are disjoint and
$d(a)+d(b)\le n-2$. When both lie outside $U$, every vertex of $U$
is nonadjacent to at least one of them, and hence contributes at least
one to $D$. When exactly one lies in $U$, that vertex has degree at
most $n-5$, since the other has degree at least three. It contributes
at least four, and each other vertex of $U$ contributes at least one.
When both lie in $U$, their total contribution is at least $n$, and
that of the other vertices of $U$ is at least $k-2$. Consequently
\begin{equation}\label{eq:d3-integrated-deficit}
 D\ge k,\qquad e(G)\le f_n(k)-k/2;
 \qquad D\ge k+3\quad\text{if }\{a,b\}\cap U\ne\varnothing.
\end{equation}

\emph{Case 1: $n\ge11$.}
The quadratic $f_n(k)-k/2$ has leading coefficient $3/2$, so its maximum
for $4\le k\le\lfloor n/2\rfloor$ occurs at an endpoint.
The difference between $\mu$ and its value at $k=4$ is $n-10$.
At the other endpoint, that difference is $(a-2)(a-6)/2$ when
$n=2a$, and $(a^2-6a+6)/2$ when $n=2a+1$.
These differences are positive for $n\ge11$, with the sole exception
$n=12$, $k=6$, where the difference is zero.
In that case $D\le6$. A diametral pair meeting $U$ would give $D\ge9$.
Otherwise both its degree bounds are six, so it contributes at least
two, in addition to the contribution at least six from $U$. This is
also impossible. Thus $k=3$, and the two vertices of $L$ have degree
three.

Delete these two vertices. The remaining graph has at most three
missing edges. For any missing edge $pq$, its endpoint degree sum in
the graph of missing edges is at most four: $pq$ is counted twice,
and every other missing edge is counted at most once. Its endpoint degree sum
in $G$ is therefore at least $2(n-3)-4=2n-10\ge n+1$.
All missing edges within the remaining graph can be added. The
observation leading to \eqref{eq:d3-false-twins} now proves the result.

\emph{Case 2: $n=10$.}
Here $e(G)\ge31$, and $k\in\{3,4,5\}$.
Suppose first that $k=4$. Then $D\le4$, and
\eqref{eq:d3-integrated-deficit} implies that a diametral pair $x,y$
lies outside $U$. All four units of deficit are contributed by $U$,
so every vertex outside $U$ attains its degree bound. Thus $x,y$ both
have degree four and belong to $L$. Each vertex of $U$ misses exactly
one of $x,y$ and has no other nonneighbor. The third vertex of $L$
is adjacent to all four vertices of $U$, which exhausts its degree.
Consequently the disjoint four-element neighborhoods of $x,y$ both
lie in the seven-element set $U\cup W$, a contradiction.

Suppose next that $k=5$. Then $D\le8$, and every vertex outside $U$
has degree bound five. If a diametral pair has exactly one vertex in
$U$, its contribution to $D$ is at least $9+5-8=6$, in addition to
at least four from the other vertices of $U$. If both vertices lie
in $U$, their contribution alone is at least ten. Hence a diametral
pair $x,y$ lies outside $U$. Write the deficit in $U$ as $5+s$.
The pair contributes at least two, so $0\le s\le1$.
Let $Z=V(G)\setminus(U\cup\{x,y\})$. At most $s$ edges between $U$
and $Z$ are missing, since every vertex of $U$ already misses at
least one of $x,y$. The three vertices of $Z$ have total degree at
most fifteen, and at least $15-s$ of these incidences lead to $U$.
Thus at most $s$ edges join $Z$ to $\{x,y\}$.
The disjointness of $N(x),N(y)$ yields $d(x)+d(y)\le5+s$.
On the other hand, the deficit outside $U$ is at most $3-s$, so
$d(x)+d(y)\ge10-(3-s)=7+s$, a contradiction.

Therefore $k=3$. Delete the two degree-three vertices $x,z$.
If $xz$ is an edge, the remaining graph has at most two missing
edges; each can be added, since its degree sum is at least
$2(10-3)-3=11$. The initial observation excludes this case.
Suppose that $xz$ is absent. There are now at most
three missing edges in the remaining graph, and a diametral pair
must involve $x$ or $z$.
If $x,y$ is such a pair with $y$ in the remaining graph, the missing
edges are precisely the three edges from $y$ to $N(x)$. Each has
degree sum at least $14-4+1=11$, where the last term counts the edge
to $x$ at its other end. Hence they can all be added.

It remains that $x,z$ form a diametral pair. Their neighborhoods are
disjoint triples in the eight-vertex remaining graph. If no edges are missing, the initial observation applies. Otherwise,
a nonempty graph with at most three edges that is neither a triangle
nor a three-edge star has an edge with endpoint degree sum at most three:
otherwise its three edges would be pairwise intersecting, which
forces precisely those two forms. Applied to the missing edges,
such an edge has degree sum in $G$ at least $14-3=11$ and can be
added. In either exceptional form, some edge has an endpoint in
$N(x)\cup N(z)$, since only two vertices lie outside this union.
That edge has degree sum at least $14-4+1=11$ and can also be added.
With at most two missing edges left, all remaining edges can be added.
Again \eqref{eq:d3-false-twins} and its consequence finish the case.

\emph{Case 3: $n=9$.}
Here $e(G)\ge24$, and $k=3$ or $4$. We first prove that $G$ has
two vertices of degree three. This follows immediately if $k=3$,
so suppose that $k=4$. Then $D\le6$. The four vertices of $U$ have
degree bound eight, and the five other degree bounds are $4,4,4,5,5$.
A diametral pair $x,y$ lies outside $U$, by
\eqref{eq:d3-integrated-deficit}. Write the deficit in $U$ as $4+s$;
then the deficit outside $U$ is at most $2-s$.
The pair cannot have bounds five and five, since its deficit would
be at least three. If its bounds are four and five, its deficit is
at least two, forcing $s=0$ and $d(x)+d(y)=7$.
Each of the other three vertices outside $U$ is adjacent to all of
$U$, and their bounds are $4,4,5$. Together they send at most one
edge to $\{x,y\}$. Since $N(x)$ and $N(y)$ are disjoint, this would
imply $d(x)+d(y)\le4+1=5$.

Thus both bounds are four. Let $Z$ be the other three vertices
outside $U$, whose bounds are $4,5,5$. There are at most $s$ missing
edges between $U$ and $Z$. Their total degree bound is fourteen,
so at most $2+s$ edges join $Z$ to $\{x,y\}$. Therefore
\[
 6+s\le d(x)+d(y)\le4+(2+s)=6+s.
\]
The first inequality uses the bound $2-s$ for the deficit outside
$U$. Equality throughout implies $D=6$, $e(G)=24$, and the following
facts: $Z$ is independent; every vertex of $Z$ attains its degree
bound; exactly $s$ edges between $U$ and $Z$ are missing; $U$ is a
clique; and each vertex of $U$ is adjacent to exactly one of $x,y$.
Indeed, an edge within $Z$ uses two degree incidences in the upper
bound, while a missing edge within $U$ uses two units of the deficit
beyond the four already forced by $x,y$. Either would make the upper
bound strict. Since $d(x)+d(y)\le7$, we have $s\le1$.
If $s=0$, minimum degree three and $d(x)+d(y)=6$ prove the claim.

Suppose that $s=1$. Then $d(x),d(y)$ are three and four.
All three vertices of $Z$ are adjacent to exactly one of $x,y$,
and exactly one edge between $U$ and $Z$ is missing. This edge must
meet the vertex $v\in Z$ whose degree bound is four: otherwise $v$
would have four neighbors in $U$ and one in $\{x,y\}$.
Write its other endpoint as $u$, and let $T=U\setminus\{u\}$.
Every vertex of $T$ has degree seven; its only missing edge has
its other endpoint in $\{x,y\}$ and can be added. Thus all three
vertices of $T$ become universal.
In the graph on the six vertices outside $T$, the degrees of $u,v$
and the other two vertices of $Z$ are $3,1,2,2$, respectively.
There are four edges from $\{u\}\cup Z$ to $\{x,y\}$, so the degrees
of $x,y$ within this graph are $r,4-r$ for some $0\le r\le4$.
Their total degrees are obtained by adding three. Consequently
there is at most one vertex of total degree at most three and at
most two of total degree at most four. Neither $k=3$ nor $k=4$
can satisfy Lick's obstruction in this closure graph, a contradiction.
We have proved the existence of a degree-three pair.

Delete such a pair $x,z$, and write $Q=G-\{x,z\}$.
If $xz$ is an edge, $Q$ has at most two missing edges. A diametral
pair must have one end in $\{x,z\}$ and the other in $Q$; suppose
it is $x,y$. The vertex $y$ is nonadjacent to $z$ and to the two
neighbors of $x$ in $Q$. The latter are exactly the two missing
edges in $Q$. The degree of $y$ is four, and their other endpoints
have degree at least six. Both edges can be added, contrary to
\eqref{eq:d3-false-twins}, which would require $xz$ to be absent.

Suppose now that $xz$ is absent, and write $S=N(x)$ and $T=N(z)$.
If $x,y$ is a diametral pair with $y\in Q$, the missing edges in $Q$
are precisely the three edges from $y$ to $S$.
For such an edge $yv$, the vertex $y$ has three neighbors in $Q$,
and $v$ has five neighbors in $Q$ and is adjacent to $x$.
If $y\in T$ or $v\in T$, their degree sum is therefore at least
ten. Hence if $y\in T$ or $S\cap T\ne\varnothing$, one of these
edges can be added.
Each remaining missing edge has degree sum at least
$12-3+1=10$, so the whole clique can be completed and the initial
observation applies. Otherwise $Q=S\cup T\cup\{y\}$ and
$N(y)=T=N(z)$. This is the required graph, with first layer
$\{y,z\}$, second layer $T$, third layer $S$, and last layer $\{x\}$.

The only case left is that $x,z$ form a diametral pair. Their
neighborhoods $S,T$ are disjoint, and $V(Q)=S\cup T\cup\{w\}$.
Let $F$ consist of the at most three missing edges in $Q$.
If $F$ is empty, the initial observation contradicts $S\ne T$.
For a missing edge $pq$, its degree sum in $G$ is
$12-d_F(p)-d_F(q)+a(p)+a(q)$, where $a$ is one on $S\cup T$ and
zero at $w$. Every edge whose endpoint degree sum in $F$ is at most
three can therefore be added, after which all remaining edges can
be added. If $F$ is a triangle, it has an edge with both ends in
$S\cup T$, of degree sum ten in $G$. The same holds if $F$ is a
three-edge star whose center is not $w$. Thus only a three-edge
star centered at $w$ remains.

Let $R=N_Q(w)$, which is a triple. If $R=S$ or $R=T$, then the required graph results. For example, when $R=S$, its
layers are $\{w,x\},S,T,\{z\}$; the other case is symmetric. Otherwise $R$ meets both $S$ and $T$. Each vertex of $R$
has degree seven, so an edge from $x$ to $R\cap T$ and an edge
from $z$ to $R\cap S$ can be added. Both $x,z$ now have degree four.
Every vertex of $S\cup T$ has degree at least six, so both $x,z$
can be joined to all of $S\cup T$.
Each leaf of the missing star then has degree seven, while $w$ has
degree three. The missing star edges can therefore all be added.
The only possible missing edges now lie within $\{x,z,w\}$, whose
vertices each have degree at least six; they can all be added.
This contradiction completes the case $n=9$.

\emph{Case 4: $n=8$.}
The distance layers from a diametral vertex have sizes $(1,3,3,1)$,
since each internal layer is a vertex cut of size at least three.
Write them as $x,A,B,y$. Minimum degree three makes both endpoint
joins complete. The graph on $Q=A\cup B$ has at most three missing
edges; let $F$ be their graph. For $pq\in E(F)$, the degree sum in
$G$ is $12-d_F(p)-d_F(q)$.
If $F$ is empty, or is neither a triangle nor a three-edge star,
the same missing-edge argument as above completes $Q$ to a clique.
The initial observation would then force $N(x)=N(y)$, contrary
to $A\cap B=\varnothing$.

Suppose that $F$ is a star, with center $v\in A$ after reversing
the layers if necessary. Its leaves cannot be exactly $B$, because
then deleting $A\setminus\{v\}$ separates $\{x,v\}$ from $B\cup\{y\}$.
Thus $v$ has a neighbor $b\in B$ of degree six, and the edge $xb$
can be added. Now $d(x)=4$, and every vertex of $Q\setminus\{v\}$
has degree at least five, so $x$ can be joined to all of $Q$ and
then to $y$. The degree of $y$ is now four, so it can be joined to
all of $Q\setminus\{v\}$. Each vertex of this set then has degree
at least six. Since $d(v)=3$, all missing edges from $v$ to this
set can be added, followed by $yv$. The closure is complete,
a contradiction.

Finally suppose that $F$ is a triangle meeting both $A$ and $B$.
After reversing the layers, it has one vertex in $A$ and two in $B$.
The two vertices of $A$ outside the triangle have degree six, so
both can be joined to $y$. Now $d(y)=5$, and the third vertex of
$A$ has degree four, so that edge can also be added, followed by
$xy$. Next join $x$ to the vertex of $B$ outside the triangle.
Its degree becomes five, allowing the edges to the other two
vertices of $B$ to be added. The three triangle vertices now have
degree at least five, so the missing triangle edges can be added.
This again contradicts non-Hamilton-connectedness.
Therefore $F$ is a triangle wholly within one of $A,B$, and
$G=C(1,3^I,3,1)$, as required.
\end{proof}

\subsection[Diameter four (n at least 21)]{Diameter four: $n\ge21$}

We first prove a path version of Lemma~\ref{lem:cycle}. As before,
an allowable edge is an edge of the complete consecutive-layer graph.

\begin{lemma}\label{lem:hc-path}
Let $H=C(1,s_1,\ldots,s_{d-1},1)$, where $d\ge3$ and $s_i\ge3$,
and let $G$ be a spanning $3$-connected subgraph of $H$. Write
$D_0=\{x\}$, $D_d=\{y\}$, and $r=e(H)-e(G)$.
For any two prescribed endpoints, there is a path between them
containing $x,y$. Choose a longest such path $P$ and a vertex
$v\in D_i\setminus V(P)$. Let $b_0=|N_H(v)\setminus V(P)|$,
let $t$ count the missing allowable edges from $v$ to $P$, and
write $S=N_G(v)\cap V(P)$. Orient $P$, with terminal vertex $z$,
and let $T=\{s^+:s\in S\setminus\{z\}\}$. Then
$T\cup\{v\}$ is independent, and
\begin{equation}\label{eq:hc-path-fault-count}
r\ge b_0+t+e_H(T)\ge
\begin{cases}
d_H(v)-4,&2\le i\le d-2,\\
d_H(v)-3,&i\in\{1,d-1\}.
\end{cases}
\end{equation}
In particular, $r\le2$ implies that $G$ is Hamilton-connected.
\end{lemma}
\begin{proof}
Start with a path between the prescribed endpoints. If it misses
$x$, the fan lemma supplies two internally disjoint paths from $x$
to distinct vertices of the path, with no other vertices on it.
Replacing the segment between their attachments inserts $x$.
If the new path misses $y$ and contains at least three vertices,
take a three-fan from $y$ to the path. In path order, its three
attachments determine two segments with disjoint interiors.
At least one of these interiors avoids $x$; replacing that segment
by the corresponding two fan branches inserts $y$ and retains $x$.
If the current path has only two vertices, one is $x$, and a two-fan
from $y$ performs the same insertion. This proves existence.

Every vertex $w\in D_j\setminus V(P)$ is incident with a missing
allowable edge to $P$. Indeed, the $x$--$y$ subpath crosses the
boundary between $D_{j-1}$ and $D_j$ if $j\ge2$, and the boundary
between $D_1$ and $D_2$ if $j=1$. Both ends of such a crossing edge
belong to $N_H(w)$. If both were adjacent to $w$ in $G$, insertion
would produce a longer path containing $x,y$.

An edge from $v$ to a vertex of $T$ likewise permits insertion.
For $u,w\in S\setminus\{z\}$ in this order on $P$, an edge
$u^+w^+$ also produces a longer path: follow $P$ to $u$, traverse
$u,v,w$, traverse the segment from $w$ back to $u^+$, and then
continue from $w^+$ to $z$. Thus $T\cup\{v\}$ is independent.
Count the $t$ missing edges from $v$ to $P$, one missing edge to
$P$ from each of its $b_0$ allowable neighbors outside $P$, and
all edges of $H[T]$. These are disjoint collections, proving the
first inequality in~\eqref{eq:hc-path-fault-count}.

We have $|T|\ge d_H(v)-b_0-t-1$. For $2\le i\le d-2$, the
possible successor layers are covered by the three cliques
$D_{i-2}\cup D_{i-1}$, $D_i\cup D_{i+1}$, and $D_{i+2}$.
Since $\binom{j}{2}\ge j-1$, this gives $e_H(T)\ge|T|-3$.
For $i=1$, the two cliques $D_0\cup D_1$ and $D_2\cup D_3$
suffice, giving $e_H(T)\ge|T|-2$; the other boundary is symmetric.
Substitution proves the remaining inequalities. The full-chain
degrees are at least eight in the interior and six at the boundary.
Hence an omitted vertex forces $r\ge3$, proving the last assertion.
\end{proof}

\begin{lemma}\label{lem:d4-clique-extensions}
Let $R$ be a clique.
\begin{enumerate}
\item Add three vertices $u,v,w$, with $uv$ their only mutual edge.
Their neighborhoods $P,Q,Y$ in $R$ satisfy $|P|,|Q|\ge2$,
$|P\cup Q|\ge3$, $|Y|\ge3$, and $Y\cap(P\cup Q)=\varnothing$.
Then the resulting graph is Hamilton-connected.
\item Add three independent vertices $u,v,w$, with neighborhoods
$P,Q,Y$ in $R$, where $|P|=|Q|=3$, $|Y|\ge3$, and
$P\cap Y=\varnothing$. The resulting graph is not
Hamilton-connected if and only if $Q=P$, or $|Y|=3$ and $Q=Y$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), it suffices to retain two vertices in each of $P,Q$ so that
their union still has at least three vertices. We use the following
fact about a clique: a matching extends to a spanning path between
two prescribed endpoints, provided no matching edge joins those
endpoints. To see this, treat each matching edge as a block, order
the blocks and remaining vertices with the prescribed endpoints
first and last, and expand the blocks in the required orientations.

If both endpoints lie in $R$, choose distinct $p\in P,q\in Q$
and distinct $c,d\in Y$ so that neither $pq$ nor $cd$ joins the
endpoints. These choices are possible because $|P\cup Q|\ge3$
and $|Y|\ge3$, and the two edges are disjoint. Extend them to a
spanning path in $R$ and replace them by $p,u,v,q$ and $c,w,d$.
For endpoints $u,s$ with $s\in R$, choose $q\in Q\setminus\{s\}$
and a spanning $q$--$s$ path in $R$ containing an edge within $Y$.
Insert $w$ into that edge and prepend $u,v$; the case $v,s$ is
symmetric. For endpoints $w,s$, choose $c\in Y\setminus\{s\}$
and a spanning $c$--$s$ path containing an edge $pq$ with
$p\in P,q\in Q$. Insert $u,v$ into this edge and prepend $w$.
For endpoints $u,v$, choose distinct $p\in P,q\in Q$, insert $w$
into a spanning $p$--$q$ path through an edge of $Y$, and attach
$u,v$ at the ends. For endpoints $u,w$, use $u,v,q$, a spanning
$q$--$c$ path in $R$, and $c,w$, with $q\in Q,c\in Y$.
The case $v,w$ follows by interchanging $u,v$.

For (ii), if two of the outside vertices have the same three-element
neighborhood, deleting that neighborhood leaves at least three
components. A spanning path with both endpoints in that neighborhood
would leave at most two components, a contradiction.
Suppose neither equality in the statement holds, and write $m=|R|$.
Hamilton-connected closure uses the threshold $m+4$.

If $|Y|\ge4$, every vertex of $P$ has degree at least $m$, so an
edge from $w$ to $P$ can be added. Now $d(w)\ge5$, and every vertex
of $R$ has degree at least $m-1$; hence all remaining edges from $w$
to $R$ can be added. Since $Q\ne P$, choose $q\in Q\setminus P$.
It now has degree at least $m+1$, allowing the addition of $uq$.
Then $d(u)\ge4$ and every vertex of $R$ has degree at least $m$,
so all edges from $u$ to $R$ can be added. The edges from $v$ to
$R$ follow, because $d(v)\ge3$ and the degrees in $R$ are now at
least $m+1$. Finally the three outside vertices have degree $m$;
as $m\ge7$, all their mutual edges can be added.

Suppose $|Y|=3$. If $Q\cap P\ne\varnothing$, a common neighbor
has degree $m+1$, allowing an edge from $w$ to it. The new degree
$d(w)\ge4$ allows all remaining edges from $w$ to $P$, after
which $d(w)\ge6$ allows every edge from $w$ to $R$. The preceding
closure argument now applies. If $Q\cap Y\ne\varnothing$, interchange
$u$ and $w$. Otherwise $P,Q,Y$ are pairwise disjoint. When both
endpoints lie in $R$, choose one edge in each triple, none joining
the endpoints, extend this matching to a spanning path in $R$, and
insert $u,v,w$. If exactly one endpoint is outside $R$, attach it
to a vertex of its triple different from the other endpoint, and
use a matching edge in each of the other two triples. If both
endpoints are outside $R$, choose an attachment in each of their
triples and an edge in the remaining triple. In either case the
attachments are distinct, and the matching avoids the forbidden
edge between them. The same construction produces the required
spanning path.
\end{proof}

\begin{lemma}\label{lem:d4-core-star}
Let $n\ge21$ and $k\in\{3,4,5\}$. Let $H$ have consecutive
clique layers $\{x\},A,B,C,\{y\}$ of orders $1,3,n-k-5,k,1$.
Suppose that $G$ is a spanning $3$-connected subgraph of $H$ with
at most $n-2k$ missing allowable edges. Apply Hamilton-connected
closure only to pairs in $S=A\cup B\cup C$, until no such edge
can be added. The complement of the resulting graph on $S$ is
empty or a star, apart from isolated vertices.
\end{lemma}
\begin{proof}
Write $N=|S|=n-2$ and $a(z)=|N_G(z)\cap\{x,y\}|$ for $z\in S$.
All three edges at $x$ and at least three edges at $y$ are present.
Thus $a(z)\in\{0,1\}$, and at least six vertices have $a(z)=1$.
Every vertex with $a(z)=0$ belongs to $B\cup C$ and has at most
three nonneighbors in $H[S]$.

Let $F$ be the complement after the indicated closure. Initially
there are $3k$ nonedges between $A,C$, and at most $n-2k$ further
nonedges. Therefore $e(F)\le3k+n-2k=N+k+2\le N+7$.
Write $s=N-4\ge15$. A vertex $z$ has degree
$N-1-d_F(z)+a(z)$ in the closed graph. Since each remaining
nonedge has degree sum at most $n=N+2$, every $pq\in E(F)$
satisfies
\begin{equation}\label{eq:d4-core-degree}
d_F(p)+d_F(q)\ge s+a(p)+a(q).
\end{equation}

Suppose $F$ is nonempty. Let $\delta$ be its least positive degree
and $M$ its number of nonisolated vertices. If $3\le\delta\le s/2$,
all $\delta$ neighbors of a vertex of degree $\delta$ have degree
at least $s-\delta$. Consequently $M\ge s-\delta+1$, and summing
degrees yields
\[
e(F)\ge\frac{\delta(s-\delta)+(M-\delta)\delta}{2}
\ge\frac{\delta(2s-3\delta+1)}2
\ge\min\left\{3s-12,\frac{s(s+2)}8\right\}>s+11.
\]
The penultimate inequality follows from concavity in $\delta$ on
$[3,s/2]$, and the last holds for $s\ge15$.
If $\delta>s/2$, then $M\ge\delta+1$ and
$e(F)\ge\delta(\delta+1)/2>s(s+2)/8>s+11$.
Both cases contradict $e(F)\le N+7=s+11$.

Suppose $\delta=1$, and let $z$ be the neighbor of a leaf.
Equation~\eqref{eq:d4-core-degree} implies $d_F(z)\ge s-1$.
If every edge is incident with $z$, we are done. Otherwise choose
$pq\in E(F)$ with $z\notin\{p,q\}$. There are at least $s-1$
edges incident with $p$ or $q$, and at most two of these are incident
with $z$. Hence $e(F)\ge(s-1)+(s-1)-2=2s-4$.
As $s\ge15$ and $e(F)\le s+11$, equality must hold throughout:
$s=15$, $e(F)=26$, $d_F(z)=14$, and $d_F(p)+d_F(q)=15$.
Both $zp,zq$ are edges, and every edge is incident with at least
one of $z,p,q$. Assume $d_F(q)\le d_F(p)$, so $d_F(q)\le7$.
If $d_F(q)\ge3$, then $q$ has a neighbor outside $\{z,p,q\}$.
That neighbor has degree at most three, contradicting
\eqref{eq:d4-core-degree}. Thus $d_F(q)=2$ and $d_F(p)=13$.
Applying~\eqref{eq:d4-core-degree} to a leaf edge at $z$ and to
$pq$ shows $a(z)=a(p)=0$.

It remains that $\delta=2$. Let $p,q$ be the neighbors of a vertex
of degree two. Then $d_F(p),d_F(q)\ge s-2$ and $M\ge s-1$.
Every other nonisolated vertex has degree at least two, so
$e(F)\ge s+M-4\ge2s-5$. It follows that $M\le15$ and $s\le16$.
If $M=s-1$, the maximum possible degree is $s-2$, and
\eqref{eq:d4-core-degree} on the two edges at the chosen vertex
implies $a(p)=a(q)=0$. The only other possibility is
$s=M=15$, in which case $e(F)=26$ and equality in the degree
sum gives $d_F(p)=d_F(q)=s-2$ and again $a(p)=a(q)=0$.

Thus, in either case where $F$ has not already been shown to be a
star, there are two distinct vertices with $a=0$ and $F$-degree
at least $N-6$. Each is incident with at least $N-9$ missing
allowable edges of the original graph, because at most three of
its nonneighbors are forced by the layers. Their incident missing
edges number at least $2(N-9)-1=2N-19>N-4$, since $N\ge19$.
This contradicts the deletion bound $n-2k\le N-4$.
Therefore $F$ is empty or a star.
\end{proof}

\begin{theorem}\label{thm:d4-exact-extremal}
For $n\ge21$, every $3$-connected non-Hamilton-connected graph $G$
of order $n$ and diameter four satisfies $e(G)\le\binom{n-3}{2}$.
Equality holds if and only if $G$ has consecutive layers of orders
$(1,3,n-9,3,2)$, with complete joins between consecutive layers,
all internal layers complete, and the last layer independent.
\end{theorem}
\begin{proof}
The stated graph remains connected after any two vertices are
deleted: each internal layer is still nonempty and joins both its
neighboring layers. Its diameter is four, since edges join only
equal or consecutive layers. The last two vertices have the same
three neighbors and are nonadjacent. Deleting those neighbors
leaves three components, excluding a spanning path with both
endpoints among them. Its edge count is
$\binom{n-9}{2}+6(n-9)+15=\binom{n-3}{2}$.

Conversely, suppose $G$ is non-Hamilton-connected and
$e(G)\ge\binom{n-3}{2}$. Write $q=n-11$ and
$h=33+q(q+17)/2$. The distance layers from a diametral vertex have orders
$(1,3+a,3+b,3+c,1+\ell)$, where $a+b+c+\ell=q$.
If $r$ is the number of missing allowable edges, the layer count is
\[
r+2a+2c+5\ell+ac+\ell(a+b)=h-e(G)\le q+5.
\]
For $\ell\ge1$, subtracting $q=a+b+c+\ell$ gives
$r+(\ell+1)a+(\ell-1)b+c+4\ell+ac\le5$.
Thus $\ell=1$, $a=0$, and either $c=0,r\le1$, or $c=1,r=0$.

In the first case the complete chain has orders
$(1,3,n-9,3,2)$ and at most one edge is missing. Suppose the final
pair is still adjacent. Write $S$ for the union of the three internal
layers and $N=|S|=n-3\ge18$. Its complement has at most ten edges.
After closure within $S$, a remaining complement edge would have
degree sum at least $N-5\ge13$ in that complement: the degrees
in the whole graph are $N-1-d_F(z)+a(z)$, where $a(z)\ge0$
counts neighbors outside $S$, and the closure threshold is $N+4$.
However, the degree sum at an edge of a graph with at most ten
edges is at most eleven. Hence $S$ becomes a clique.
Each vertex of the final pair has at least two neighbors in $S$,
and their neighborhoods have union of size three. The initial
singleton has all three neighbors in the first internal layer,
disjoint from these neighborhoods. Lemma~\ref{lem:d4-clique-extensions}(i)
now makes the graph Hamilton-connected, a contradiction.
Therefore the final pair is nonadjacent; its edge is the sole
missing edge, and we obtain the stated graph.

In the second case no allowable edge is missing. The internal
layers have orders $3,n-10,4$. With $N=n-3$, a vertex in the
first internal layer and a vertex in the third have degree sum
$2N-6\ge N+4$, so closure adds every edge between these layers.
They then form a clique, and Lemma~\ref{lem:d4-clique-extensions}(i)
applies to the adjacent final pair and the initial singleton.
This case is impossible as well.

Assume now $\ell=0$. Choose endpoints admitting no spanning path,
and a longest path between them containing both singleton layers,
as in Lemma~\ref{lem:hc-path}. An omitted vertex in the first
internal layer implies $r\ge a+b+3$; one in the middle implies
$r\ge q+4$; the third layer is symmetric.
Combining these inequalities with the layer count gives,
respectively, $2a+c+ac\le2$ or $2a+2c+ac\le1$.
The first allows $a=0,c\in\{0,1,2\}$ or $a=1,c=0$; the second
forces $a=c=0$. Reversing the layers when necessary, we therefore
have $a=0$ and $c=k-3$ for $k\in\{3,4,5\}$, with
$r\le q+5-2c=n-2k$.

Apply Lemma~\ref{lem:d4-core-star}, with internal layers $A,B,C$,
and denote the resulting graph by $G^*$. Write $N=n-2$.
If $A\cup B\cup C$ is a clique, closure makes the whole graph
complete. Indeed, $d(y)\ge3$ and every vertex of $A$ has degree
$N$, so all edges from $y$ to $A$ can be added. Then $d(y)\ge6$
allows its remaining edges to the clique. Next add all edges from
$x$ to the clique, using $d(x)=3$ and clique degrees at least $N$,
and finally add $xy$. This contradicts non-Hamilton-connectedness.

Otherwise the complement on $A\cup B\cup C$ is a star. Let $z$
be its center, $f$ its degree, and $a(t)=|N_{G^*}(t)\cap\{x,y\}|$.
For a leaf $p$, inequality~\eqref{eq:d4-core-degree} becomes
$f\ge N-5+a(z)+a(p)$. At least one leaf has $a(p)=1$:
if $a(z)=0$, there are at most $N-7$ other vertices with $a=0$
but $f\ge N-5$; if $a(z)=1$, there are at most $N-6$ such vertices
but $f\ge N-4$. Thus $f\ge N-4+a(z)$, whence
$d_{G^*}(z)=N-1-f+a(z)\le3$. Since $G$ is $3$-connected,
$d_{G^*}(z)=d_G(z)=3$. No closure edge was added at $z$, and
$R=(A\cup B\cup C)\setminus\{z\}$ is a clique in $G^*$.

If $z\in A$, its neighbors are $x$ and two vertices of
$(A\setminus\{z\})\cup B$. The neighborhoods of $x,z$ in $R$
have union of size at least three; otherwise deleting their union
would separate $\{x,z\}$ from the rest. They are disjoint from
the at least three neighbors of $y$ in $C$. Hence
Lemma~\ref{lem:d4-clique-extensions}(i) applies to $x,z,y$.
If $z\in C$ and $zy$ is present, the same lemma applies to $z,y,x$:
the first two have at least two neighbors each in $R$, their union
has size at least three by $3$-connectivity, and it is disjoint
from $A=N_G(x)$. Both cases contradict the choice of $G$.

If $z\in B$, then $d_H(z)=n-3$. Reducing its degree to three
requires $n-6$ missing edges. The budget $n-2k$ forces $k=3$,
with every missing edge incident with $z$. The independent vertices
$x,z,y$ have neighborhoods $A,Q,C$ in $R$, each of size three.
Lemma~\ref{lem:d4-clique-extensions}(ii) forces $Q=A$ or $Q=C$.
Thus $z$ and one of $x,y$ are nonadjacent vertices with the same
three neighbors. All other allowable edges are present, so, after
reversing the layers if necessary, $G$ is the stated graph.

Finally suppose $z\in C$ and $zy$ is absent. Then $k\ge4$, since
$y$ has degree at least three. Here $d_H(z)=n-5$, so reducing its
degree to three requires $n-8$ missing edges. The budget forces
$k=4$, again with all missing edges at $z$. Consequently
$N_G(y)=C\setminus\{z\}$ has size three, and $Q=N_G(z)$ is a
three-element subset of $(C\setminus\{z\})\cup B$.
Apply Lemma~\ref{lem:d4-clique-extensions}(ii) to the independent
vertices $x,z,y$. Since $Q\cap A=\varnothing$, it forces
$Q=C\setminus\{z\}$. Moving $z$ into the last layer yields the
stated graph. Every closure step preserves Hamilton-connectedness,
so the argument proves both the upper bound and its equality claim
for the original graph $G$.
\end{proof}

\subsection[Diameter at least five (n at least 3d-1)]{Diameter at least five: $n\ge3d-1$}

\begin{lemma}\label{lem:hc-true-twin}
Let $G$ be a Hamilton-connected graph of order at least two.
Add a new vertex $w$ adjacent to a vertex $v$ and to all neighbors
of $v$, with no other neighbors. Then the resulting graph is
Hamilton-connected. Such a new vertex is called a true twin of $v$.
\end{lemma}
\begin{proof}
Let $w$ be the new true twin of $v$. For two old endpoints, insert
$w$ immediately beside $v$ in a spanning path between them.
For endpoints $w,z$ with $z\ne v$, prepend $w$ to a spanning
$v$--$z$ path. For endpoints $v,w$, choose a neighbor $z$ of $v$,
take a spanning $v$--$z$ path, and append $w$.
\end{proof}

\begin{lemma}\label{lem:hc-tail}
Let $J$ have consecutive clique layers $B,C,D_4,\ldots,D_d$,
where $d\ge5$, $B\ne\varnothing$, each of $C,D_4,\ldots,D_{d-1}$
has at least three vertices, and $D_d$ is a singleton.
Deleting at most one edge within $C$ leaves a Hamilton-connected
graph. The same holds if $B$ is replaced by any nonempty subset.
\end{lemma}
\begin{proof}
Retain one vertex of $B$. There are now singleton end layers and
at least three vertices in each internal layer, and their distance
is $d-2\ge3$. After any two vertex deletions, each internal layer
is nonempty and all consecutive joins remain complete. Even if the
remaining vertices in $C$ are not adjacent, they all join the
nonempty next layer. Thus the graph is $3$-connected, and
Lemma~\ref{lem:hc-path} applies. Restore the remaining vertices of
$B$ as true twins, using Lemma~\ref{lem:hc-true-twin}.
\end{proof}

\begin{lemma}\label{lem:hc-three-fault-classification}
Let $H$ have consecutive clique layers $D_0,\ldots,D_d$, where
$d\ge5$, the end layers are singletons, and every internal layer
has at least three vertices. Suppose $G$ is a spanning
$3$-connected subgraph of $H$ and $e(H)-e(G)=3$.
Then $G$ is not Hamilton-connected if and only if, up to reversing
the layers, $|D_1|=|D_2|=3$ and the three missing edges are exactly
those within $D_1$.
\end{lemma}
\begin{proof}
For the stated graph, deleting $D_0\cup D_2$ leaves the three
independent vertices of $D_1$ and a nonempty connected subgraph on
$D_3\cup\cdots\cup D_d$. A spanning path with both endpoints in
the four-element set $D_0\cup D_2$ would leave at most three
components after its deletion. Thus the graph is not
Hamilton-connected.

Conversely, choose endpoints admitting no spanning path, and a
longest path $P$ between them containing $D_0=\{x\}$ and $D_d=\{y\}$.
Use the notation of Lemma~\ref{lem:hc-path}, writing $\tau$ instead
of $t$. Every omitted interior vertex would force at least four
missing edges, so all omitted vertices lie in $D_1\cup D_{d-1}$.
Choose an omitted $v\in D_1$, reversing the layers if necessary,
and write $A=D_1$, $B=D_2$, $C=D_3$.
Since $3\ge d_H(v)-3=|A|+|B|-3$, both $A,B$ have size three.
All edges from $x$ to $A$ are present, since $d_G(x)\ge3$.
Moreover, equality holds throughout
\begin{equation}\label{eq:hc-three-fault-equality}
3\ge b_0+\tau+e_H(T)
\ge b_0+\tau+|T|-2
\ge d_H(v)-3=3.
\end{equation}
The two cliques covering $T$ are $\{x\}\cup A$ and $B\cup C$.
Equality in $\binom{j}{2}\ge j-1$ means that each meets $T$ in
one or two vertices, and equality in the sum means that there is
no allowable edge between these two intersections.

Orient $P$ so that $x$ is not terminal, and write $p=x^+$.
Then $p\in A\cap T$. Also $x\notin T$, since otherwise $v$ could
be inserted immediately before $x$. Since $p$ joins every vertex
of $B$ in $H$, the other intersection contains no vertex of $B$.
Thus
\begin{equation}\label{eq:hc-three-fault-T}
T\subseteq(A\cap V(P))\cup C,
\qquad 1\le |T\cap A|,|T\cap C|\le2.
\end{equation}
Equality in the last step of~\eqref{eq:hc-three-fault-equality}
also means that the terminal vertex belongs to $N_G(v)$.
The same reasoning applies to the reverse orientation, so both
prescribed endpoints are neighbors of $v$.

If $p$ is the only vertex of $A$ on $P$, let $v,w$ be the other two.
Neither $vp$ nor $wp$ is an edge, as either would allow insertion
beside $x$. Since $x$ has just one neighbor on $P$, it is an endpoint,
and the path begins $x,p,b,\ldots$ for some $b\in B$.
If $vw$ were present, at least one of $vb,wb$ would be present,
because only one further edge can be missing. Replacing $x,p,b$
by $x,v,w,b$ or $x,w,v,b$ produces a longer path with the same
endpoints, still containing $x,y$. Hence $vw$ is missing, and
all three missing edges lie within $A$.

We may therefore assume that $v$ is the only omitted vertex of $A$.
The entire layer $B$ lies on $P$, so $b_0=0$. Equality in the edge
count implies that every missing edge not incident with $v$ lies
in $H[T]$. By~\eqref{eq:hc-three-fault-T}, the only possibilities
are the edge between the other two vertices of $A$ and one edge
within $C$. No missing edge meets $D_{d-1}$, since $d\ge5$.
Every omitted vertex has a missing edge to $P$, as proved in
Lemma~\ref{lem:hc-path}; therefore $v$ is the only omitted vertex.

Suppose first that $x$ is internal on $P$, with path neighbors
$p,q\in A\setminus\{v\}$. Insertion beside $x$ excludes both
$vp,vq$. Neither $p$ nor $q$ is an endpoint, since both endpoints
are neighbors of $v$. Their other path neighbors are distinct
vertices $b_p,b_q\in B$: a further neighbor in $A$, or a common
neighbor in $B$, would form a cycle within $P$.
At least one of $vb_p,vb_q$ is present, since only one missing edge
remains. Orient $P$ toward $x$ from that vertex of $B$.
Its successor and the successor of $x$ are $p,q$ in some order.
Their independence forces $pq$ to be missing. Again $A$ is independent.

It remains that $x$ is an endpoint. Let $z$ be the other endpoint,
and write $A\setminus\{v\}=\{p,q\}$, where $p=x^+$ and $vp$ is
missing. We have $z\in N_G(v)\subseteq\{x,p,q\}\cup B$, so
$z\in\{p,q\}\cup B$. The only possible missing edges away from
$v$ are $pq$ and one edge within $C$. In particular, both $p,q$
join every vertex of $B$. Lemma~\ref{lem:hc-tail} applies to the
subgraph on $B\cup C\cup\cdots\cup D_d$, and continues to apply
when some, but not all, vertices of $B$ are removed.
We now construct a spanning $x$--$z$ path whenever $A$ is not
independent.

First let $z\in B$. If $vq,pq$ are present, choose
$c\in B\setminus\{z\}$, begin with $x,v,q,p,c$, and finish with
a spanning $c$--$z$ path in the indicated subgraph.
If $pq$ is present and $vq$ is absent, the degree condition gives
at least two neighbors of $v$ in $B$. Choose
$c\in N_G(v)\cap(B\setminus\{z\})$ and let $e$ be the third
vertex of $B$, distinct from $z,c$. Begin with $x,v,c,p,q,e$ and
finish with a spanning $e$--$z$ path in that subgraph with $c$
removed. Finally, if $pq$ is absent and $vq$ is present, the missing
edges $vp,pq$ leave at most one missing edge from $v$ to $B$.
Choose $c,e$ as before, begin with $x,p,c,v,q,e$, and use the same
spanning $e$--$z$ path with $c$ removed. These cover all cases where
$A$ is not independent.

Now let $z\in\{p,q\}$. Since $d_G(v)\ge3$ and $vp$ is absent,
choose $c\in N_G(v)\cap B$ and $e\in B\setminus\{c\}$.
If $pq$ is present, use $x,v,c$, a spanning $c$--$e$ path through
the remaining layers, and then $p,q$ in the order ending at $z$.
If $pq$ is absent, nonindependence of $A$ implies that $vq$ is
present. For $z=p$, use $x,q,v,c$, a spanning $c$--$e$ path, and
$e,p$. For $z=q$, use $x,p,e$, a spanning $e$--$c$ path, and
$c,v,q$. Each is a spanning path with the prescribed endpoints,
a contradiction. Therefore $A$ is independent, proving the lemma.
\end{proof}

\begin{theorem}\label{thm:hc-large-diameter-extremals}
Let $d\ge5$ and $n\ge3d-1$, and write $q=n-3d+1$. The maximum
number of edges in a $3$-connected non-Hamilton-connected graph
of order $n$ and diameter $d$ is
\[
12d-18+\frac{q(q+17)}2.
\]
The extremal graphs are exactly the following graphs, up to
isomorphism. Take consecutive layers $D_0,\ldots,D_d$ with
$|D_0|=|D_d|=1$ and $|D_1|=|D_2|=|D_{d-1}|=3$.
Make $D_1$ independent, every other layer a clique, and every
consecutive join complete. The remaining $q$ vertices enlarge
one layer or two consecutive layers among $D_3,\ldots,D_{d-2}$.
When $q=0$, no layer is enlarged.
\end{theorem}
\begin{proof}
For the distance layers from a diametral vertex, write $|D_0|=1$,
$|D_i|=3+a_i$ for $1\le i<d$, and $|D_d|=1+a_d$.
Let $H$ be the complete consecutive clique chain on these layers,
$r=e(H)-e(G)$, and $h=12d-15+q(q+17)/2$. The layer identity is
\[
h-e(G)=r+2a_1+2a_{d-1}+5a_d+
\sum_{\substack{1\le i<j\le d\\j-i\ge2}}a_i a_j.
\]
If $h-e(G)\le2$, then $a_d=0$ and $r\le2$, contradicting
Lemma~\ref{lem:hc-path}. Therefore $e(G)\le h-3$.

At equality, the identity first implies $a_d=0$.
Lemma~\ref{lem:hc-path} then gives $r\ge3$, so equality forces
$r=3$, $a_1=a_{d-1}=0$, and $a_i a_j=0$ for $j-i\ge2$.
By Lemma~\ref{lem:hc-three-fault-classification}, after reversing
the layers if necessary, all missing edges lie within $D_1$ and
$a_2=0$. The nonzero $a_i$ therefore have one index, or two
consecutive indices, among $3,\ldots,d-2$. This is precisely the
family in the statement.

Conversely, after any two vertex deletions, each internal layer
of a listed graph remains nonempty. The independent layer $D_1$
is joined to the surviving vertices of $D_2$, and all consecutive
joins are complete, so the graph remains connected. Edges join
only equal or consecutive layers, and every consecutive join is
complete, giving diameter $d$. The same layer identity gives
$h-3$ edges. Finally, deleting $D_0\cup D_2$ leaves four components,
which excludes a spanning path with both endpoints in that
four-element set. Thus every listed graph is extremal.
\end{proof}

\section{Discussion}

The extremal formulas come from two different restrictions on spanning
subgraphs of complete chains. In the nonhamiltonian problem, the two
arcs of a longest cycle through a diametral pair force at least two
missing edges at every omitted vertex. The equality argument then
locates an independent triple in an internal layer. The remaining
vertices must lie away from that triple and its adjacent layers.
This is possible for every order when $d\ge6$, whereas diameters
four and five require one further missing edge except at the minimum
feasible order. The extra loss admits the insertion family
$\mathcal B(n,d)$ and the small exceptional graphs listed in
Theorem~\ref{thm:nh-large}.

For Hamilton-connectedness, the ends of the spanning path are prescribed.
The corresponding longest-path argument rules out at most two missing
edges from a complete chain whose internal layers have order at least
three. Equality with three missing edges makes a boundary triple
independent. When $d\ge5$, the surplus vertices can be placed beyond
the adjacent layer, so the loss from Ore's bound is always three.
Diameter four does not allow this placement, and its extremal graph
has a different form.

The condition $n\ge21$ in Theorem~\ref{thm:d4-exact-extremal}
is used in Lemma~\ref{lem:d4-core-star}. The remaining orders
$11\le n\le20$ form a separate finite range; the present theorem
does not determine them. For $d\ge5$, the condition $n\ge3d-1$
is necessary for $3$-connectivity and diameter $d$, and the construction
in Theorem~\ref{thm:hc-large-diameter-extremals} shows that it is
sufficient even after Hamilton-connectedness is excluded.
All proofs in the ranges stated here are independent of computer
enumeration.

Two further questions arise from the equality arguments. One is to
describe graphs whose sizes are within a fixed constant of the maxima
proved here. The missing-edge counts already restrict their possible
layer structures, but a stability theorem requires additional analysis.
Another is to impose connectivity greater than the minimum needed for
the relevant spanning property. The degree-two vertices in
$\mathcal B(n,d)$ and the independent boundary triples in Section~3
show why the constructions and equality arguments must then change.

\end{document}